\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The Hodge and Tate conjectures on all powers of binary factorization varieties}}
\definecolor{linkblue}{HTML}{164F86}
\definecolor{curveblue}{HTML}{2267A8}
\definecolor{highred}{HTML}{A73642}
\definecolor{supportgreen}{HTML}{287A5D}
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\Pp}{\mathbf P}
\newcommand{\Lef}{\mathbb L}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\Hg}{\operatorname{Hg}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Niveau}{\widetilde N}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\mon}{\mathrm{mon}}
\newcommand{\GDCH}{\operatorname{GDCH}}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Rep}{Rep}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[The Hodge and Tate conjectures for factorization varieties]{The Hodge and Tate conjectures on all powers of binary factorization varieties}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}
\subjclass[2020]{Primary 14C30, 14G17; Secondary 14F20, 14C25, 14D05}
\keywords{Hodge conjecture, Tate conjecture, Mumford--Tate conjecture, monodromy, binary forms, algebraic cycles}

\begin{document}
\begin{abstract}
For every even integer $d\ge2$, we prove the rational Hodge conjecture on every power of a very general smooth binary factorization complete intersection of dimension $d-1$. The same explicit hyperplane and Johnson-projector cycles prove the rational Tate conjecture at the generic arithmetic fibre, for every prime and after every finite extension of its parameter field. We prove the Mumford--Tate conjecture at a Hodge-generic embedding of the function field. For any finite set of primes the Tate conclusions persist outside a thin set of rational parameters, simultaneously on all powers and over every number field. One congruence class of integral parameters in an affine chart suffices. On general rational lines there are only finitely many exceptions of any bounded degree. We compute the geometric monodromy group as a product of independent
symplectic groups. A Grassmannian Radon transform gives irreducibility
and a triangular formula for the Picard--Lefschetz ranks separates
the factors.

The proof determines the homological and numerical tensor categories and the entire abelian-type part on every power. A universal Chow projector realizes that part through one geometric curve; it is constructed by inverting scalar pairing matrices and exists on every smooth fibre over its original field. We compute all algebraic intermediate Jacobians. When $4\mid d$, every algebraic intermediate Jacobian of every power of the free factor-exchange quotient vanishes. For $d\ge4$, generalized Hodge and refined niveau agree with Hodge coniveau on all powers whenever the effective Hodge weight is at most $2d-5$. Independent mixed products satisfy the corresponding statements. The first support condition beyond this range is the primitive exterior square of the top symplectic factor, of Hodge level $2d-4$.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.235\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.19\textwidth}@{}}
\toprule
\textbf{Result} & \textbf{Scope} & \textbf{Proof}\\
\midrule
Tate on rational fibres & All powers for a finite set of primes off a thin set over $\Q$. Finitely many exceptions of bounded degree on a general line & \cref{thm:hilbert} \\
Mumford--Tate & Generic fibre at a Hodge-generic embedding, every $\ell$ & \cref{cor:mt} \\
Effective Johnson motives & Every smooth fibre over every characteristic-zero field & \cref{thm:ladder} \\
Independent full monodromy & Full even-degree Grassmannian family & \cref{thm:monodromy} \\
Hodge and Tate on all powers & Very general complex fibre; generic arithmetic field, all $\ell$, all finite extensions & \cref{sec:hodge-tate} \\
Tensor category & Common-similitude product; homological, numerical and motivated morphisms agree & \cref{thm:tannaka} \\
Universal abelian Chow summand & Every smooth fibre; maximal Hodge part at very general fibres & \cref{thm:abelian-projector} \\
Generalized Hodge and niveau & All powers, $k-2c\le2d-5$; all coniveaux on a single incidence & \cref{sec:coniveau} \\
Universal Chow classes & Divisor ring; middle-degree square Franchetta; universal correspondence vanishing & \cref{sec:chow} \\
\bottomrule
\end{tabularx}
\end{center}

\section{The varieties and the main results}
\label{sec:introduction}

Let $S_a=k[s,t]_a$ over a field $k$ of characteristic zero. A $d$-dimensional subspace $V\subset S_{2d}$ defines
\begin{equation}\label{eq:Xj}
 X_j(V)=\{([F],[G])\in\Pp(S_j)\times\Pp(S_{2d-j}):FG\in\Pp(V)\},
 \qquad 0\le j\le d.
\end{equation}
Write $X=X_d(V)$ and $n=d-1$. The equations of $X$ are $d+1$ symmetric bilinear equations in $\Pp^d\times\Pp^d$. If $X$ is geometrically smooth, it is a Calabi--Yau complete intersection: $K_X\simeq\mathcal O_X$ and $H^a(X,\mathcal O_X)=0$ for $0<a<n$. The case $d=2$ is a genus-one curve, elliptic after choosing a point. The factor exchange $\tau(F,G)=(G,F)$ is free. We denote its quotient by $Q_X$.

Let $B_d\subset G_d=\Gr(d,S_{2d})$ be the open set where $X$ is smooth. It is nonempty by Bertini, because the universal multiplication incidence is smooth. The term \emph{very general} means outside a countable union of proper closed algebraic subsets of $B_d(\C)$. All statements about very general fibres below hold on one such complement simultaneously for every tensor degree.

We use rational Chow groups and Chow motives unless integral coefficients are specified. The Lefschetz motive $\Lef$ realizes $\Q(-1)$. Put $d=2e$ for the main theorems. There are self-transpose algebraic projectors $p_i$ and a decomposition in Chow motives
\begin{equation}\label{eq:main-decomp}
 h(X)=\bigoplus_{a=0}^{n}\Lef^a{}^{\oplus b_a}\ \oplus\ \bigoplus_{i=e+1}^{d}M_i,
 \qquad b_a=\min(a+1,d-a),
\end{equation}
where $W_i=H^n(M_i)$ is the only nonzero realization of $M_i$. These projectors arise from the Johnson graphs on subsets of the roots of a binary form. We construct them in \cref{sec:johnson}. The lower-dimensional effective models of $M_i$ have dimensions
\begin{equation}\label{eq:qi}
 q_i=2i-d-1,\qquad M_i=R_i\Lef^{d-i},\qquad R_i\subset h(Y_i).
\end{equation}
The first model $C=Y_{e+1}$ is a curve, and $R_{e+1}=h^1(C)$.

\begin{theorem}[Monodromy, Hodge and Tate]\label{thm:main}
For every even $d=2e\ge2$ the following assertions hold.
\begin{enumerate}[label=(\roman*)]
\item The full geometric algebraic monodromy group on middle cohomology over $B_d$ is connected and equals
\[
 H_{\mon}=\prod_{i=e+1}^{d}\Sp(W_i).
\]
At a very general complex fibre this is also the Hodge group.
\item At a very general complex fibre every rational Hodge class on every power $X^r$ is a linear combination of products of hyperplane classes and pullbacks of the $p_i$ on disjoint pairs of factors. In particular rational Hodge holds in every codimension on every power.
\item Set $K_d=\Q(G_d)$ and let $X_\eta/K_d$ be the generic fibre. For every prime $\ell$, every finite extension $L/K_d$, and every $r,p\ge0$, the map
\[
 \CH^p(X_{\eta,L}^{r})\otimes\Q_\ell\longrightarrow
 H^{2p}_{\mathrm{\acute et}}(X_{\eta,\overline K_d}^{r},\Q_\ell(p))^{\Gal(\overline K_d/L)}
\]
is surjective. Its target is spanned by the same cycles, defined already over $K_d$. For a Hodge-generic complex embedding the Mumford--Tate conjecture holds for all $\ell$.
\item For any fixed finite set of primes these Tate assertions hold simultaneously outside one thin subset of $B_d(\Q)$ over every number field. On a general rational line in a Grassmannian chart only finitely many closed points of bounded degree can fail them, over any finite extension of their residue fields.
\end{enumerate}
These statements extend to independent mixed products of finitely many even-degree families, to the lower and dual incidences, to the free quotients, and to their Chow-motive summands and tensor constructions.
\end{theorem}

The mixed-product statement uses a very general point of the product parameter space. The arithmetic field is the function field of that product. On repeated powers of one fibre, a Johnson color denotes one fixed summand of that fibre; distinct independent family parameters give distinct colors.

\begin{theorem}[The abelian part and algebraic intermediate Jacobians]\label{thm:abelian-main}
Let $X$ be a very general even-degree fibre, and let $\mathcal T_X$ be its rational Hodge tensor category with Tate structures. If $\mathcal T_{\ab}$ is the category generated by $H^1$ of complex abelian varieties and Tate structures, then
\begin{equation}\label{eq:ab-intersection}
 \mathcal T_X\cap\mathcal T_{\ab}=\langle H^1(C),\Q(1)\rangle.
\end{equation}
For every $r$, an explicit universal Chow projector on $X^r$ has abelian-type image and realizes the entire abelian-type Hodge substructure. The projector exists over the original field on every smooth fibre; its maximality is asserted at very general complex fibres.

Every algebraic intermediate Jacobian satisfies
\[
 J_a^p(X^r)\sim J(C)^{M_{r,p}},
\]
where the integers $M_{r,p}$ are given by \cref{eq:jacobian-multiplicity}. If $4\mid d$, then
\[
 J_a^p(Q_X^r)=0\qquad\text{for every }p,r.
\]
For $d\equiv2\pmod4$, the same multiplicity formula for $Q_X$ retains the even Johnson colors and the invariant ambient multiplicities.
\end{theorem}

\begin{theorem}[A uniform generalized-Hodge range]\label{thm:ghc-main}
Let $d\ge4$ be even and $X$ very general. On every power, for all $k,c\ge0$ with $0\le k-2c\le2d-5$,
\begin{equation}\label{eq:ghc-range}
 \Niveau^cH^k(X^r,\Q)=N^cH^k(X^r,\Q)=N_H^cH^k(X^r,\Q).
\end{equation}
Here $N$, $N_H$ and $\Niveau$ are geometric coniveau, Hodge coniveau and refined niveau, respectively. The same range holds on powers and mixed products of the lower incidences, dual incidences and free quotients associated with $X$, using their Tate twists. For independent even degrees $d_a\ge4$, the uniform bound is $k-2c\le\min_a(2d_a-5)$. Elliptic factors impose no additional bound.

Generalized Hodge holds in every degree and coniveau on each individual very general incidence $X_j$, $Y_j$, and on $Q_X$. For $d=2$ it holds on all powers.
\end{theorem}

The geometric proof occupies \cref{sec:geometry,sec:johnson,sec:radon,sec:conormal,sec:monodromy}. The conormal calculation gives rank-one monodromy separately on each Johnson factor and separates the factors by a triangular matrix. The projectors are relative correspondences. Once the Galois image at a point is large enough, the same cycles account for every invariant tensor there. The finite quotient detecting the image is independent of the tensor degree.

\section{Smooth incidences and their effective motives}\label{sec:geometry}

\subsection{Smoothness from the middle incidence}

\begin{lemma}\label{lem:smoothness}
If $X_d(V)$ is geometrically smooth, then every $X_j(V)$ is a smooth geometrically integral $(d-1)$-fold. For $j<d$ it is $k$-rational. The projective space $\Pp(V)$ contains a squarefree form.
\end{lemma}
\begin{proof}
Binary multiplication
\[
 \mu_j:\Pp(S_j)\times\Pp(S_{2d-j})\longrightarrow\Pp(S_{2d})
\]
is finite: a binary form has finitely many divisors of a given degree. Both spaces are smooth of the same dimension, so miracle flatness makes $\mu_j$ finite flat, of degree $\binom{2d}{j}$. Hence $X_j$ has dimension $d-1$ and is the complete intersection of $d+1$ divisors of type $(1,1)$.

At $(F,G)$ write $D=\gcd(F,G)$ and $g=\deg D$. Dividing by $D$ and using coprimality gives
\begin{equation}\label{eq:differential-image}
 F S_{2d-j}+G S_j=D S_{2d-g}.
\end{equation}
A singularity of $X_j$ therefore supplies a nonzero $\lambda\in V^\perp$ annihilating the right side. Over an algebraic closure factor $FG/D^2$ into two forms of degree $d-g$ and multiply both by $D$. Their middle factorization has greatest common divisor divisible by $D$, so the same $\lambda$ witnesses a singularity of $X_d$. This proves smoothness. Connectedness of a positive-dimensional ample complete intersection, followed by smoothness, gives geometric integrality; $X_0=\Pp(V)$ is immediate.

For $j<d$, the projection $X_j\to\Pp(S_j)$ is surjective since
\[
 \dim(V\cap F S_{2d-j})\ge d-j>0.
\]
Its generic fibre is a projective space over $k(\Pp(S_j))$. The dimension calculation forces its dimension to be $d-j-1$, which proves rationality.

If every form of $\Pp(V)$ had a repeated root, split two occurrences of a generic repeated root between the two middle factors. The resulting point of the finite geometric generic fibre has a nonzero vertical tangent. This contradicts generic separability of the finite map from the integral smooth variety $X_d$ in characteristic zero.
\end{proof}

The same differential calculation shows that the factor exchange is free. At a diagonal point $(F,F)$ the equations depend to first order only on the sum of two projective tangent vectors, a space of dimension $d$. Their required rank is $d+1$. Adjunction gives $K_X=\mathcal O_X$, and the residue description of a top form gives
\begin{equation}\label{eq:swap-form}
 \tau^*|H^{n,0}(X)=(-1)^d.
\end{equation}

\subsection{Dual incidences and Cayley's trick}

Choose $L:S_{2d}\to k^{d+1}$ with kernel $V$. If $F\in S_j$, let $A_j(F)=L\circ(F\cdot-)$ and define
\begin{equation}\label{eq:Yj}
 Y_j=\{([F],[\lambda])\in\Pp(S_j)\times\Pp^d:A_j(F)^t\lambda=0\}.
\end{equation}
It is cut out by $2d-j+1$ equations of type $(1,1)$ and has expected dimension $q_j=2j-d-1$.

\begin{lemma}\label{lem:dual-smooth}
Every nonempty $Y_j$ is smooth of dimension $q_j$. It is empty if $q_j<0$. If $q_j\ge0$, it is nonempty, and
\[
 K_{Y_j}=\mathcal O_{Y_j}(2d-2j,d-j).
\]
For $q_j>0$ it is geometrically integral.
\end{lemma}
\begin{proof}
A linear relation among the Jacobian rows at $(F,\lambda)$ is a nonzero right-kernel vector $G$ with $A_j(F)G=0$ and $\lambda\,dA_j(F)(G)=0$. These equations say that $(F,G)$ is singular on $X_j$, contrary to \cref{lem:smoothness}. The equations are consequently a regular sequence whenever the locus is nonempty. Nonemptiness in nonnegative expected dimension follows because the product of their ample divisor classes is nonzero. Adjunction gives the canonical bundle. Connectedness and smoothness give the last assertion.
\end{proof}

\begin{lemma}[Two Cayley decompositions]\label{lem:cayley}
For $0\le j<d$ there is an isomorphism of rational Chow motives
\begin{equation}\label{eq:two-cayley}
 h(X_j)\simeq h(\Pp^j\times\Pp^{d-j-1})\oplus h(Y_j)\Lef^{d-j}.
\end{equation}
For $j=d$ one has $h(X_d)\simeq h(Y_d)$.
\end{lemma}
\begin{proof}
Put $m=d+1$, $N=2d-j+1$ and consider
\[
 \mathcal G_j=\{\lambda^tA_j(F)G=0\}
 \subset\Pp^j\times\Pp^{N-1}\times\Pp^{m-1}.
\]
This is the smooth Cayley hypersurface for either of the regular sections defining $X_j$ and $Y_j$. Jiang's Cayley formula \cite[Corollary 3.4]{Jiang} gives
\begin{align*}
 h(\mathcal G_j)&\simeq\bigoplus_{a=0}^{m-2}h(\Pp^j\times\Pp^{N-1})\Lef^a\oplus h(X_j)\Lef^{m-1},\\
 h(\mathcal G_j)&\simeq\bigoplus_{b=0}^{N-2}h(\Pp^j\times\Pp^{m-1})\Lef^b\oplus h(Y_j)\Lef^{N-1}.
\end{align*}
The difference of the two explicit Tate lists is
$h(\Pp^j)\Lef^{m-1}(1+\cdots+\Lef^{d-j-1})$.

Finite Tate summands can be cancelled here. For completeness, if $T\oplus M\simeq T\oplus N$ and $\End(T)=\Q$, an invertible $T$-to-$T$ scalar is eliminated by a Schur complement. If that scalar is zero, the inverse identities split a copy of $T$ in both $M$ and $N$. In those splittings elementary row and column operations isolate an invertible two-by-two scalar block, leaving an isomorphism of the remaining summands. This cancels one copy of $T$; iteration cancels a finite Tate list. No finite-dimensionality of the other motives is required. Cancel the common lists above and then the common Lefschetz twist.
\end{proof}

\section{Boolean correspondences and the Johnson decomposition}\label{sec:johnson}

\subsection{Exact correspondence identities}

Over the squarefree locus of $\Pp(V)$, the fibre of $X_j$ is the set of $j$-subsets of the $2d$ roots. Let $U_j:X_j\dashrightarrow X_{j+1}$ denote the containment correspondence and $D_{j+1}=U_j^t$ the deletion correspondence. We always mean the closure of this incidence, with its cycle class.

Every such incidence and every composition is finite over $\Pp(V)$. The intersections defining composition have the expected dimension $n$. Hence a cycle identity checked on the squarefree open extends to the whole fibre: a possible error would be an $n$-dimensional cycle finite over a proper closed subset of $\Pp(V)$, which cannot exist. This also works in the universal family. In particular,
\begin{equation}\label{eq:boolean}
 D_{j+1}U_j-U_{j-1}D_j=(2d-2j)\id.
\end{equation}

On the vector space of $j$-subsets, the kernel of $D_j$ has dimension
\begin{equation}\label{eq:harmonic-dimension}
 \binom{2d}{j}-\binom{2d}{j-1}.
\end{equation}
Indeed the commutator \cref{eq:boolean}, or induction with the usual positive scalar product on subset vectors, makes $U_{j-1}$ injective for $j\le d$. On the copy raised from level $i$, $D_{j+1}U_j$ has eigenvalue
\begin{equation}\label{eq:gram-eigenvalue}
 (j+1-i)(2d-j-i).
\end{equation}
All these numbers are nonzero before the middle level.

The Johnson adjacency on level $j$ is $J_j=U_{j-1}D_j-j\id$. On the index-$i$ summand its eigenvalue is $(j-i)(2d-j-i)-i$. At the middle level,
\begin{equation}\label{eq:johnson-projector}
 \theta_i=(d-i)^2-i,\qquad
 p_i=\prod_{\substack{0\le a\le d\\a\ne i}}
       \frac{J_d-\theta_a\Delta_X}{\theta_i-\theta_a}.
\end{equation}
These are exact mutually orthogonal Chow projectors summing to $\Delta_X$. They are self-transpose because $J_d$ is. The inverse Gram scalars in \cref{eq:gram-eigenvalue} identify their occurrences on consecutive levels. We denote the corresponding common motive by $P_i$; on the higher indices $P_i=M_i$.

The permutation module on $j$-subsets is absolutely multiplicity-free. To see this directly, its symmetric-group commutant has dimension $j+1$, since orbits on pairs are indexed by intersection size. The $j+1$ distinct rational eigenvalues of $J_j$ already span that commutant. Each eigenspace is therefore absolutely irreducible. These are the usual two-row Specht modules, but the commutant argument gives the precise irreducibility needed below.

\begin{theorem}[The all-smooth motive decomposition]\label{thm:ladder}
Under the sole assumption that $X_d$ is geometrically smooth,
\begin{align}
 h(X_j)&\simeq\bigoplus_{i=0}^jP_i,\label{eq:ladder1}\\
 P_0&=h(\Pp^{d-1}),\qquad
 P_i=\bigoplus_{a=i}^{d-i-1}\Lef^a\quad
 (1\le i\le\lfloor d/2\rfloor).\label{eq:ladder-tate}
\end{align}
An empty sum is zero. If $i_0=\lceil(d+1)/2\rceil$ and $i\ge i_0$, there are effective direct summands $R_i\subset h(Y_i)$ such that
\begin{equation}\label{eq:effective-ladder}
 h(Y_i)\simeq h(\Pp^{q_i})\oplus h(Y_{i-1})\Lef\oplus R_i,
 \qquad P_i\simeq R_i\Lef^{d-i}.
\end{equation}
The realization of $R_i$ is concentrated in degree $q_i$. If $q_i>0$, it has a nonzero $(q_i,0)$ part. Moreover
\begin{equation}\label{eq:chow-range}
 \CH_a(P_i)=0\quad\text{for }a<d-i\text{ or }a>i-1.
\end{equation}
The factor exchange acts on $P_i$ by $(-1)^i$.
\end{theorem}
\begin{proof}
The Boolean splittings give \cref{eq:ladder1}. At index zero the finite map to $\Pp(V)$ identifies the constant subset summand with $h(\Pp(V))$. When $Y_j$ is empty, \cref{eq:two-cayley} makes $h(X_j)$ a sum of Tate motives. Subtracting consecutive explicit Tate multiplicities gives \cref{eq:ladder-tate}; direct summands of these Tate sums have no hidden summands because their endomorphism algebras are products of rational matrix algebras.

For $i\ge i_0$, compare the two instances of \cref{eq:two-cayley} for $i$ and $i-1$, using $h(X_i)=h(X_{i-1})\oplus P_i$. Cancellation of the common Tate list gives
\[
 h(Y_i)\Lef^{d-i}\simeq h(\Pp^{q_i})\Lef^{d-i}
 \oplus h(Y_{i-1})\Lef^{d-i+1}\oplus P_i.
\]
This is \cref{eq:effective-ladder}; it makes $R_i$ an effective summand rather than a formal difference. Weak Lefschetz and duality show that consecutive $X_i$ have identical ambient cohomology in the higher range, so $P_i$ realizes only middle cohomology. The other terms in \cref{eq:effective-ladder} have zero $(q_i,0)$ part. Since $K_{Y_i}=\mathcal O(2d-2i,d-i)$ is globally generated and $Y_i$ is nonempty, it has a nonzero section. Thus the $(q_i,0)$ part survives in $R_i$. The Chow range follows from effectivity, dimension $q_i$, and the twist $d-i$.

Finally, complementing a middle subset commutes with the symmetric group and acts by $(-1)^i$ on the index-$i$ module. One can compute the sign on the harmonic vector obtained by choosing one element from each of $i$ disjoint pairs with alternating signs, then raising it to the middle level. Complement reverses each of those choices. The identity lifts to Chow by the same finite-support argument.
\end{proof}

For even $d=2e$, $P_e=0$, and \cref{eq:ladder-tate} gives exactly the Tate part of \cref{eq:main-decomp}. The first positive-dimensional model is
\[
 C=Y_{e+1}\subset\Pp^{e+1}\times\Pp^{2e},
 \qquad 3e\text{ equations of type }(1,1).
\]
Its usual curve decomposition gives
\begin{equation}\label{eq:curve-genus}
 P_{e+1}=h^1(C)\Lef^{e-1},\qquad
 g(C)=1+\frac{(e-1)(2e+1)}{e+1}\binom{3e}{e}.
\end{equation}
Indeed $K_C=\mathcal O_C(2e-2,e-1)$, and intersecting it with $(x+y)^{3e}$ gives $2g-2$. Over a nonclosed field a rational degree-one zero-cycle, obtained by normalizing any closed point, gives the curve projectors.

The effective extreme Hodge types of $W_i$ are
\begin{equation}\label{eq:extreme-types}
 (i-1,d-i)\quad\text{and}\quad(d-i,i-1),
\end{equation}
so its exact Hodge level is $q_i$. The genera in \cref{eq:curve-genus} begin $1,26,295,2674$ for $d=2,4,6,8$.

\subsection{Integral action on zero-cycles}

\begin{proposition}\label{prop:integral-parity}
For every characteristic-zero field $k$, every smooth $X_d(V)$ and every extension $K/k$,
\[
 \tau_*=(-1)^d\quad\text{on }\CH_0(X_K)^0\text{ with integral coefficients}.
\]
If $k=\C$ and $d\ge4$ is even, $\tau_*$ is the identity on the whole integral group $\CH_0(X_K)$ for every $K/\C$.
\end{proposition}
\begin{proof}
Let $A_j$ be the containment correspondence from level $j$ to the middle level, with $A_d=\Delta_X$. For middle subsets $S,T$,
\[
 (A_jA_j^t)_{S,T}=\binom{|S\cap T|}{j},\qquad
 \Gamma_\tau=\sum_{j=0}^{d}(-1)^jA_jA_j^t.
\]
The last equality is binomial inversion and holds integrally in Chow by finite support. Every term with $j<d$ factors through the smooth rational variety $X_j$, whose integral degree map on zero-cycles is universally an isomorphism. This proves the degree-zero assertion.

For even $d\ge4$, the complex variety $X$ has Albanese zero. Roitman's torsion theorem \cite{Roitman} makes $\CH_0(X)^0$ torsion-free. If $o\in X(\C)$ and $a=\tau(o)-o$, then $\tau_*a=a$ by the first assertion, whereas $\tau_*a=-a$ by $\tau^2=1$. Hence $a=0$. Base change of this equality, together with the degree-zero statement over $K$, proves the assertion on all zero-cycles. The elliptic endpoint is excluded from this last assertion.
\end{proof}

\section{Radon transforms and absolute irreducibility}\label{sec:radon}

We now work over $\C$ and take $d=2e$. Let $\mu:\Pp(S_d)^2\to\Pp(S_{2d})$ be middle multiplication. On the squarefree open its coefficient system is the permutation representation on $d$-subsets. The full symmetric group occurs as root monodromy: exchanging two neighboring simple roots gives a transposition, and such exchanges generate the symmetric group. The preceding commutant calculation decomposes that coefficient system into distinct absolutely irreducible systems $\mathcal S_i$, $0\le i\le d$.

Since a finite map is small, its direct image has no additional proper-support terms:
\begin{equation}\label{eq:finite-IC}
 \mu_*\Q[2d]=\bigoplus_{i=0}^{d}\mathcal K_i,
 \qquad\mathcal K_i=\IC(\mathcal S_i).
\end{equation}
Consider the projective incidence
\[
 \mathcal I=\{([F],V):F\in V\}\subset\Pp(S_{2d})\times G_d,
 \qquad p:\mathcal I\to\Pp(S_{2d}),\quad q:\mathcal I\to G_d.
\]
The fibres of $p$ are $\Gr(d-1,2d)$ and have dimension $d^2-1$. The normalized Grassmannian Radon functor is
\begin{equation}\label{eq:radon}
 \mathscr R(\mathcal K)=Rq_*p^*\mathcal K[d^2-1].
\end{equation}

\begin{lemma}[Radon transform]\label{lem:radon-input}
For a nonconstant simple perverse sheaf $\mathcal K$ on projective space, its Grassmannian Radon transform has at most one nonconstant simple perverse constituent. All other perverse cohomology constituents are constant. Distinct simple objects remain distinct after quotienting by constant objects.
\end{lemma}
\begin{proof}
Brylinski's Theorem 5.5(i),(iii) \cite{Brylinski} states that the normalized transform is perverse-exact modulo locally constant objects and induces an equivalence onto its Radon image in that quotient. Projective space and the Grassmannian are simply connected, so locally constant objects here are constant. For the geometric direct images used below, the decomposition theorem \cite{BBD} gives semisimplicity. A simple object in the quotient can consequently have exactly one nonconstant simple constituent before taking the quotient. This also proves the assertion about distinct objects.
\end{proof}

Let $\overline f:\overline{\mathcal X}\to G_d$ be the entire family, including singular fibres. Its total space is a smooth Grassmann bundle over $\Pp(S_d)^2$, because a coefficient plane containing a fixed product line is a $\Gr(d-1,2d)$. Proper base change gives
\begin{equation}\label{eq:radon-family}
 \mathscr R(\mu_*\Q[2d])
 =R\overline f_*\Q[\dim G_d+n].
\end{equation}
Over $B_d$ the index-$i$ middle coefficient system is $\mathbb W_i=p_iR^nf_*\Q$.

\begin{proposition}\label{prop:irreducibility}
For every $i=e+1,\ldots,d$, $\mathbb W_i$ is nonzero, absolutely irreducible and nonconstant. These coefficient systems are pairwise nonisomorphic. In $\mathscr R(\mathcal K_i)$, the only nonconstant perverse constituent is the full-support middle extension of $\mathbb W_i$.
\end{proposition}
\begin{proof}
The effective extreme type in \cref{eq:extreme-types} proves nonvanishing. The Grassmann-bundle description of $\overline{\mathcal X}$ gives $H^n(\overline{\mathcal X},\Q)=0$, because $n$ is odd and both its base and fibre have only even cohomology. The global invariant-cycle theorem \cite[\S4]{DeligneHodge} therefore gives
\[
 H^n(X,\Q)^{\pi_1(B_d)}=0.
\]
In particular no $\mathbb W_i$ has a constant summand. This remains true after extending coefficients to $\C$.

The decomposition theorem applies to \cref{eq:radon-family}. By \cref{lem:radon-input}, $\mathscr R(\mathcal K_i)$ has only one possible nonconstant simple constituent. Its nonzero restriction $\mathbb W_i$ to $B_d$ forces that constituent to have full support. Thus $\mathbb W_i$ is absolutely irreducible and there are no additional nonconstant proper-support constituents for that index. The equivalence in the Radon quotient separates the different indices.
\end{proof}

The final assertion is needed for local monodromy ranks. A local node contributes a local vanishing cycle, but its image in global cohomology can have relations. The full-support result will identify the exact contribution for each higher Johnson index.

\section{Conormal divisors and exact collision ranks}\label{sec:conormal}

\subsection{All divisorial singularity types}

At a middle pair $(F,G)$ with $D=\gcd(F,G)$ of degree $g$, \cref{eq:differential-image} says that a conormal functional lies in
\[
 \operatorname{Ann}(D S_{2d-g})\subset S_{2d}^*.
\]
The projective incidence of such pairs and nonzero conormal functionals, with exact greatest-common-divisor degree $g$, is irreducible of dimension $2d-1$. Indeed $D$, the two coprime residual factors and the projective functional contribute respectively $g$, $2(d-g)$ and $g-1$ parameters. On a dense open, $D$ and the residual product are squarefree and disjoint. If $\alpha_1,\ldots,\alpha_g$ are the roots of $D$, the conormal has the form
\begin{equation}\label{eq:evaluation-functional}
 \lambda=\sum_{a=1}^g c_a\operatorname{ev}_{\alpha_a},\qquad c_a\ne0.
\end{equation}

Adjoin a coefficient plane with $FG\in V\subset\ker\lambda$. For fixed conormal data this is $\Gr(d-1,2d-1)$, of dimension $d(d-1)$. Thus the resulting incidence has dimension $\dim G_d-1$. The complement of the stated dense open has dimension at most $\dim G_d-2$ and creates no additional divisorial discriminant component.

\begin{proposition}\label{prop:conormal-divisors}
For even $d$, the divisorial discriminant of the middle family has exactly the irreducible components $\Delta_g$, $e\le g\le d$, arising from these incidences. A general fibre over $\Delta_g$ has
\begin{equation}\label{eq:node-number}
 N_g=\binom{2d-2g}{d-g}
\end{equation}
ordinary double points and no other singularities. These nodes smooth to first order in a transverse parameter.
\end{proposition}
\begin{proof}
If $g<e$, a general coefficient plane in the incidence meets $D^2S_{2d-2g}$ in vector-space dimension $d-2g+1$. Every corresponding form supplies singular factorizations with the same $D$ and $\lambda$. Thus the incidence-to-$G_d$ map has fibre dimension at least $d-2g$, and its image has codimension at least $d-2g+1\ge3$. These strata are not divisorial.

Suppose $g\ge e$. Fix $F_0=D^2H$ with $D,H$ squarefree and disjoint, and choose $\lambda$ as in \cref{eq:evaluation-functional}. A general $d$-plane $V\subset\ker\lambda$ through $F_0$ satisfies
\[
 V\cap D^2S_{2d-2g}=kF_0.
\]
Its singular factorizations are exactly
\[
 (F,G)=(DU,DW),\qquad UW=H,\quad\deg U=\deg W=d-g,
\]
of which there are $N_g$.

Here is the node calculation. The quadratic form defined by the unique conormal equation is $\lambda(\dot F\dot G)$, of rank $2g$ on the ambient tangent space. The kernel of $d\mu$ has dimension $g$ and consists of directions $(UR,-WR)$, modulo the scaling direction $R\in kD$. On it the form is
\begin{equation}\label{eq:node-quadratic}
 -\sum_{a=1}^g c_a U(\alpha_a)W(\alpha_a)R(\alpha_a)^2.
\end{equation}
Evaluation at the $g$ roots identifies $S_g/kD$ with $k^g$, so this is nondegenerate. Its orthogonal complement in the ambient tangent space has residual rank $g$. The other $d$ linear equations leave $d-g$ further tangent directions, and these can be chosen nondegenerately exactly when $d-g\le g$. This is our range. Nondegeneracy at all finitely many factorizations is a simultaneous nonempty open condition.

For completeness, no other singularities remain. The singular locus of the first hypersurface $\lambda(FG)=0$ consists of pairs both divisible by $D$, because every coefficient $c_a$ is nonzero. Its product lies in $D^2S_{2d-2g}$, whose intersection with $V$ is the single line $kF_0$. Away from the finite fibre over $F_0$, Bertini applies to the remaining hyperplanes through that product point. At the other factorizations of $F_0$, the first hypersurface is smooth, and the remaining equations can again be chosen transversely. Finally, changing the value of the conormal equation at $F_0$ smooths every displayed node to first order. The conormal relation is unique at each node. These facts show that the images are divisors, that their generic types have the stated greatest-common-divisor degree, and hence that the divisors are distinct. The dimension estimate for all remaining conormal data proves completeness.
\end{proof}

\subsection{The local Johnson module}

Near $F_0=D^2H$, the $g$ colliding root pairs give commuting transpositions $s_1,\ldots,s_g$. Let
\[
 E_g=2^{-g}\prod_{a=1}^g(1-s_a)
\]
on the middle-subset permutation module. A basis for its image is indexed by $(d-g)$-subsets $T$ of the $2d-2g$ residual roots: choose one root from each colliding pair, append $T$, and alternate over the $2^g$ choices. Denote the column matrix of these vectors by $B_g$.

The local map in each colliding pair is the ordinary quadratic ramification map. At a node, the nondegenerate linear combination \cref{eq:node-quadratic} has one vanishing sphere, with the sign character for every colliding transposition. Consequently the local vanishing-cycle space, with its Johnson correspondence action, is exactly $\im E_g$. This description also follows by taking the product of the one-dimensional anti-invariant local double-cover spaces before the transverse Morse section.

\begin{lemma}[Collision matrix]\label{lem:collision-matrix}
The residual middle Johnson adjacency satisfies
\begin{equation}\label{eq:collision-intertwiner}
 J_dB_g=B_g(J_{d-g}-g\id),\qquad B_g^tB_g=2^g\id.
\end{equation}
The index-$i$ local vanishing space has dimension
\begin{equation}\label{eq:collision-rank}
 m_{i,g}=\begin{cases}
 \displaystyle\binom{2d-2g}{i-g}-\binom{2d-2g}{i-g-1},&i\ge g,\\[4pt]
 0,&i<g.
 \end{cases}
\end{equation}
Binomial coefficients outside their range are zero.
\end{lemma}
\begin{proof}
The columns of $B_g$ have disjoint supports and contain $2^g$ coefficients of square one. This proves the Gram identity. A Johnson exchange within a colliding pair changes the alternating sign and contributes $-g$. Exchanges between residual roots give $J_{d-g}$. Exchanges that leave the one-root-per-pair condition cancel in pairs. This proves the first identity.

The residual index $i-g$ has eigenvalue $(d-i)^2-(i-g)$. Subtracting $g$ gives $\theta_i$. Its dimension is \cref{eq:harmonic-dimension} for the $2d-2g$ residual roots, proving \cref{eq:collision-rank}.
\end{proof}

\begin{proposition}[Global Picard--Lefschetz ranks]\label{prop:global-ranks}
Let $T_g$ be monodromy around a general point of $\Delta_g$. For every higher index $i=e+1,\ldots,d$,
\begin{equation}\label{eq:global-ranks}
 \rk(T_g-1)|W_i=m_{i,g}.
\end{equation}
In particular $m_{i,i}=1$ and $m_{j,i}=0$ for $j<i$.
\end{proposition}
\begin{proof}
Take a transverse disk to $\Delta_g$. Proper base change identifies the index-$i$ vanishing-cycle space of \cref{eq:radon-family} with the local module computed in \cref{lem:collision-matrix}. By \cref{prop:irreducibility}, the only nonconstant constituent of $\mathscr R(\mathcal K_i)$ is $\IC(\mathbb W_i)$. Constant summands have zero vanishing cycles on the disk, and there are no other proper-support constituents for this index. The vanishing cycles of the middle extension of a local system on a punctured disk have dimension $\rk(T_g-1)$. This proves equality, including the possible global relations among node cycles.
\end{proof}

The restriction to higher indices in this argument matters. For example, when $d=4$ the divisor $\Delta_2$ has six nodes, while its ranks on $W_3\oplus W_4$ add to five. The missing local index belongs to a proper-support constituent, rather than to smooth-fibre middle cohomology.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[anchor=west] at (0,3.25) {$d=4$: conormal degree and global node ranks};
 \foreach \x/\lab in {0.8/$g$,2.5/$N_g$,5.0/$W_3$,7.2/$W_4$}
   \node at (\x,2.6) {\lab};
 \draw[gray] (0,2.25)--(8.3,2.25);
 \foreach \y/\g/\nn/\aa/\bb in {1.65/2/6/3/2,.75/3/2/1/1,-.15/4/1/0/1}{
   \node at (.8,\y) {$\Delta_{\g}$};
   \node at (2.5,\y) {\nn};
   \node[text=curveblue] at (5,\y) {\aa};
   \node[text=highred] at (7.2,\y) {\bb};
 }
 \draw[supportgreen,very thick,rounded corners] (4.62,.40) rectangle (5.38,1.10);
 \draw[supportgreen,very thick,rounded corners] (6.82,-.50) rectangle (7.58,.20);
 \draw[-{Latex},supportgreen,thick] (7.95,-.15)--(9.0,-.15)
   node[right,text width=3cm,align=left]{rank one on $W_4$ alone};
 \draw[-{Latex},supportgreen,thick] (4.62,.75)--(4.2,.75)--(4.2,-1.15)--(9.0,-1.15)
   node[right,text width=3cm,align=left]{then isolate the $W_3$ factor};
 \node[anchor=west,text width=8.1cm,align=left] at (0,-1.85)
 {At $\Delta_2$, the local six-dimensional node space has a one-dimensional global relation. The Radon calculation retains the exact ranks $3+2$.};
\end{tikzpicture}
\caption{The triangular collision ranks separate the two symplectic factors. The framed entries are the rank-one monodromies used in the descending Lie-algebra argument. The first row records the local-to-global relation that an unqualified count of nodes would miss.}
\label{fig:collision}
\end{figure}

\section{The full independent symplectic group}\label{sec:monodromy}

\begin{lemma}[A rank-one symplectic criterion]\label{lem:transvection}
Let $H\subset\Sp(W)$ be a connected algebraic subgroup over a characteristic-zero field. If its standard action is absolutely irreducible and $H$ contains a nontrivial rank-one unipotent, then $H=\Sp(W)$.
\end{lemma}
\begin{proof}
Extend scalars to an algebraic closure. The logarithm of a rank-one symplectic unipotent is a nonzero multiple of
$N_v:w\mapsto\langle v,w\rangle v$. Thus $\operatorname{Lie}H$ contains $N_u$ for every $u\in H\cdot v$. That orbit spans $W$.

Join two orbit vectors when their symplectic product is nonzero. The spans of distinct connected components of this graph are mutually orthogonal. Each such span is nondegenerate: a radical vector would be orthogonal to the whole orbit and hence to $W$. Thus there are finitely many components, giving an orthogonal direct sum. Connectedness of $H$ fixes each component, and irreducibility leaves only one.

For $\langle u,v\rangle\ne0$, the bracket $[N_u,N_v]$ is a nonzero multiple of the symmetric tensor $u\odot v$ under $\mathfrak{sp}(W)\simeq\Sym^2W$. Hence $N_{u+v}$ lies in the Lie algebra. More generally, if all squares of a subspace $U$ are present and $v$ pairs nontrivially with $U$, the same bracket supplies $u\odot v$ for an open set of $u\in U$, hence by linearity for every $u\in U$. It supplies every square in $U+kv$. A finite connected collection of orbit vectors spanning $W$ now gives all of $\Sym^2W$. Therefore $\operatorname{Lie}H=\mathfrak{sp}(W)$, and connectedness proves the claim.
\end{proof}

\begin{theorem}\label{thm:monodromy}
For every even $d=2e\ge2$,
\[
 H_{\mon}=\prod_{i=e+1}^d\Sp(W_i),
\]
including connectedness of the full geometric algebraic monodromy group.
\end{theorem}
\begin{proof}
At a general point of every divisorial discriminant component, \cref{prop:conormal-divisors} gives ordinary double points. Since $n$ is odd, the Picard--Lefschetz formula \cite[Expos\'es XIV--XV]{SGA7} makes monodromy a product of commuting symplectic transvections in disjoint vanishing cycles, and it is unipotent. The Grassmannian $G_d$ is simply connected. General position for disks shows that $\pi_1(B_d)$ is normally generated by meridians about the divisorial discriminant; subsets of complex codimension at least two add no generators. In characteristic zero every unipotent element of an algebraic group lies in its identity component, through its one-parameter exponential subgroup. Consequently the entire algebraic monodromy group is connected.

Its projection to each $\Sp(W_i)$ is absolutely irreducible by \cref{prop:irreducibility}, and \cref{prop:global-ranks} gives a rank-one unipotent at $\Delta_i$. Thus each projection is full by \cref{lem:transvection}.

It remains to exclude identifications between factors. Let $\mathfrak h\subset\bigoplus_i\mathfrak{sp}(W_i)$ be the joint Lie algebra and put $\mathcal N_g=\log T_g$. At $g=d$, the triangular rank formula makes $\mathcal N_d$ nonzero only in the last factor. The ideal it generates in $\mathfrak h$ projects to a nonzero ideal of the simple Lie algebra $\mathfrak{sp}(W_d)$, and hence supplies that whole factor. Suppose the factors with index greater than $i$ have been obtained. Subtract their components from $\mathcal N_i$; the remainder is a nonzero element supported only in the $i$th factor. The same ideal argument supplies $\mathfrak{sp}(W_i)$. Descending induction gives the whole direct sum. The connected group with this Lie algebra is the asserted product.
\end{proof}

\begin{corollary}\label{cor:hodge-group}
At a very general point, $\Hg(\bigoplus_iW_i)=\prod_i\Sp(W_i)$. After the weight-one normalization $U_i=W_i(e-1)$ and adjoining $\Q(-1)$, the Mumford--Tate group is
\begin{equation}\label{eq:common-GSp}
 G=\{((g_i),t):\langle g_iu,g_iv\rangle=t\langle u,v\rangle\text{ for every }i\}.
\end{equation}
\end{corollary}
\begin{proof}
The fixed-part theorem puts connected geometric monodromy inside the derived generic Mumford--Tate group \cite[\S5]{Andre}. The algebraic projectors and polarizations bound the Hodge group above by the displayed product of symplectic groups, so equality follows. Adjoining the weight torus gives \cref{eq:common-GSp}: the map
\[
 \mathbf G_m\times\prod_i\Sp(U_i)\longrightarrow G,
 \qquad(a,(s_i))\longmapsto((as_i),a^2)
\]
is a central isogeny. Weight one here specifies the weight, not the two Hodge types of an abelian variety.
\end{proof}

\section{Hodge and Tate classes on powers}\label{sec:hodge-tate}

\subsection{The explicit Hodge generators}

Write $x,y\in\CH^1(X)$ for the two hyperplane classes. On $X^r$, choose an even set of positions $I$, a perfect matching $\mathcal P$ of $I$, and a Johnson color $i(a,b)\in\{e+1,\ldots,d\}$ on every pair. Choose an ambient polynomial $\alpha_c(x,y)$ on every unused position. Then set
\begin{equation}\label{eq:pairing-cycles}
 \Gamma_{\mathcal P,\alpha}
 =\prod_{\{a,b\}\in\mathcal P}\operatorname{pr}_{ab}^*p_{i(a,b)}
   \cdot\prod_{c\notin I}\operatorname{pr}_c^*\alpha_c(x,y).
\end{equation}
The supports of distinct edges use disjoint factors. Consequently their K\"unneth interpretation is the tensor product of the corresponding inverse-polarization tensors, with the usual Koszul signs for odd middle cohomology.

\begin{proposition}\label{prop:hodge-generators}
At a very general fibre, the classes \cref{eq:pairing-cycles} span the rational Hodge classes in every degree on every power. All linear relations in their fixed pure-middle tensor spaces are the symplectic Pfaffian relations, separately in each color. If $\dim W_i=2g_i$, the first relation of color $i$ occurs on $2g_i+2$ positions.
\end{proposition}
\begin{proof}
The K\"unneth decomposition separates ambient Tate factors from occurrences of the $W_i$. By \cref{cor:hodge-group}, Hodge tensors on the latter are invariants of the independent product of symplectic groups. The first fundamental theorem says that they are generated by pairings of equal colors; the second gives their Pfaffian relations \cite[Theorems 2.2 and 2.13]{RubeyWestbury}. The projected diagonals $p_i$ realize the required pairings, and the ambient classes realize all remaining Tate factors. This proves both assertions in every tensor degree.

The exceptional loci where additional rational tensors become Hodge are countably many algebraic Hodge loci, by Cattani--Deligne--Kaplan \cite{CDK}. Removing their proper components once gives the simultaneous assertion for all powers.
\end{proof}

The statement is a presentation of spaces of cycle classes. It imposes no rational-equivalence relation on a Chow Pfaffian. On the level of cohomology rings, the pullbacks of $x,y$ and the finite list of two-factor projectors generate every Hodge class.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.45cm,y=1cm,font=\small]
 \foreach \i in {1,...,6}{\fill (\i,0) circle (2pt);\node[below=5pt] at (\i,0) {$\i$};}
 \draw[curveblue,very thick] (1,0) to[out=70,in=110] node[above] {$p_{e+1}$} (4,0);
 \draw[highred,very thick] (2,0) to[out=75,in=105] node[above] {$p_d$} (3,0);
 \node[above=7pt,text=supportgreen] at (5,0) {$x^a y^b$};
 \node[above=7pt,text=supportgreen] at (6,0) {$x^c y^f$};
 \node[align=center] at (3.5,-1.15)
 {$\operatorname{pr}_{14}^*p_{e+1}\cdot\operatorname{pr}_{23}^*p_d
    \cdot\operatorname{pr}_5^*(x^ay^b)\cdot\operatorname{pr}_6^*(x^cy^f)$};
\end{tikzpicture}
\caption{An algebraic representative of a colored pairing tensor. Every factor occurs in at most one edge; unpaired factors contribute ambient Tate classes. The same construction works in every codimension and every tensor degree.}
\label{fig:pairings}
\end{figure}

For reference, the pure-middle invariant dimension in the stable range is
\begin{equation}\label{eq:stable-invariants}
 \dim\left((\bigoplus_iW_i)^{\otimes2s}\right)^{\Hg(X)}
 =e^s(2s-1)!!\qquad(s\le\min_i g_i).
\end{equation}
There are $(2s-1)!!$ matchings and $e$ independent color choices on each edge. In this range no color meets a Pfaffian relation.

\subsection{Exact ranks}

The ranks require no period calculation. The tangent-normal sequence and the class $(x+y)^{d+1}$ give
\begin{equation}\label{eq:euler-rank}
 \chi(X_j)=[x^jy^{2d-j}]
 \frac{(x+y)^{d+1}(1+x)^{j+1}(1+y)^{2d-j+1}}
 {(1+x+y)^{d+1}}.
\end{equation}
For $i\ge e+1$, consecutive incidences have the same even ambient cohomology, and their only new cohomology is odd middle cohomology. Hence
\[
 \dim W_i=\chi(X_{i-1})-\chi(X_i).
\]
Expanding \cref{eq:euler-rank} gives the following first cases; subscripts on symplectic groups throughout this paper denote the dimension of the standard representation.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
$d$ & $\dim X$ & Successive higher Johnson ranks \\
\midrule
2&1&2\\
4&3&52, 54\\
6&5&590, 2356, 1770\\
8&7&5348, 45346, 108384, 68390\\
\bottomrule
\end{tabular}
\end{center}
In particular the threefold group is $\Sp_{52}\times\Sp_{54}$; its first factor comes from the genus-$26$ curve and its second contains the holomorphic three-form.

\subsection{All primes and all finite arithmetic extensions}

\begin{theorem}\label{thm:arithmetic}
The arithmetic assertion of \cref{thm:main} holds. On the weight-one normalized middle summands together with $\Q_\ell(-1)$, the algebraic arithmetic Galois group over $K_d$, and over every finite extension of $K_d$, is the common-similitude group $G_{\Q_\ell}$ of \cref{eq:common-GSp}.
\end{theorem}
\begin{proof}
The universal equations, hyperplanes, containment correspondences and rational projectors are defined over $\Q$. Betti--\'etale comparison \cite[\S21]{Milne} identifies the geometric algebraic monodromy on the $\ell$-adic middle summands with
\[
 \prod_i\Sp(W_{i,\ell}).
\]
The absolute Galois representation at the generic point has the full family fundamental-group image. Its invariants therefore lie in the geometric invariant space. The first fundamental theorem identifies that space in every appropriately twisted even degree with the classes of \cref{eq:pairing-cycles}. Those cycles are defined over $K_d$, so their twisted classes are fixed by the entire arithmetic group. The two containments prove equality and the Tate surjectivity.

A finite extension $L/K_d$ gives a finite-index Galois subgroup. Its intersection with the geometric subgroup still has finite index. A finite-index subgroup of a Zariski-dense subgroup of a connected algebraic group has the same Zariski closure. Thus the geometric invariants and their explicit generators remain unchanged after every finite extension. The argument applies independently to every prime $\ell$ and every tensor degree.

Finally, the algebraic projectors and pairings put the arithmetic group inside $G_{\Q_\ell}$. Its derived kernel already contains the full product of symplectic groups. The common multiplier is the action on $\Q_\ell(-1)$, whose image is Zariski dense in $\mathbf G_m$ over this finitely generated characteristic-zero field and after every finite extension. Hence the arithmetic group is all of $G_{\Q_\ell}$.
\end{proof}

\begin{corollary}[Generic Mumford--Tate conjecture]\label{cor:mt}
Choose an embedding $K_d\hookrightarrow\C$ giving a Hodge-generic complex point. For every prime $\ell$, the connected algebraic Galois group is the scalar extension of the Mumford--Tate group, on the full cohomology with Tate structures and on every tensor construction and algebraically defined direct summand.
\end{corollary}
\begin{proof}
One may avoid both the countably many Hodge exceptions and all proper subvarieties over $\overline{\Q}$, so such embeddings exist. Under comparison, \cref{cor:hodge-group,thm:arithmetic} give the very same subgroup~\eqref{eq:common-GSp}, with the same projectors and multiplier. The cohomology is recovered by undoing the twists and adjoining the ambient classes. On a tensor construction or a summand take the algebraic image of this connected group.
\end{proof}

\subsection{Rational parameters and bounded-degree points}

\begin{theorem}\label{thm:hilbert}
Let $B$ be a product of finitely many of the smooth parameter spaces of even degrees, and fix a nonempty finite set $S$ of primes.
\begin{enumerate}[label=(\roman*)]
\item Outside a thin subset of $B(\Q)$ the joint image on the normalized middle cohomologies and Tate lines for $\ell\in S$ is the full joint arithmetic image of $\pi_1(B)$, up to conjugation.
\item In the standard open affine chart of the product of Grassmannians, take a general line over $\Q$ and restrict it to $B$. For each $D\ge1$, outside finitely many closed points of degree at most $D$, the image at every point of degree at most $D$ is open of uniformly bounded index in the family image at each $\ell\in S$.
\end{enumerate}
In both cases, at all the indicated points, the full algebraic group for each such prime is the common-similitude product. The rational Tate conjecture holds on every mixed power over every finite extension of the residue field, with the same generators and relations as at the generic point. The representations on those powers are semisimple.
\end{theorem}
\begin{proof}
Transport along geometric paths identifies the stalks. Fix invariant lattices, possible by compactness. For (i) let $A$ be the compact joint image and choose an open normal subgroup $U$ cut out by sufficiently deep congruences at the finitely many primes. It is a product of finitely generated pro-$\ell$ groups. Indeed a closed subgroup of a finite product of pro-groups at distinct primes splits into its projections by taking limits of integral powers, and closed subgroups of compact $\ell$-adic Lie groups are analytic. Its Frattini subgroup $\Phi(U)$ is characteristic and open, since each factor has finite quotient by the closure of its commutators and $\ell$th powers. A closed subgroup surjecting onto $A/\Phi(U)$ meets $U$ in a subgroup surjecting onto $U/\Phi(U)$ and hence contains $U$. Thus it is all of $A$. Apply Hilbert irreducibility~\cite{SerreHI} to the connected finite \'etale cover for this single quotient. Equivalently the bad points lie in the images of the intermediate covers for its maximal proper subgroups. The chart is rational, so the Hilbert set is Zariski dense.

For (ii) apply the same finite-quotient test to the geometric image over $\overline{\Q}$. The corresponding connected finite \'etale cover remains connected over a general affine line, by successive Bertini irreducibility for the inverse images of hyperplanes under a dominant generically finite map to the chart. At each cut before the last the image has dimension at least two. The open condition admits rational lines. Restriction to the chart leaves the fundamental group image unchanged since the base is smooth and the chart dense. Hence the geometric image on the line is the full geometric image, and so is the arithmetic image by the fundamental group sequences over $\Q$.

For each $\ell$ the geometric Lie algebra on the line is the whole direct sum of the symplectic Lie algebras. Indeed it is stable under the Zariski-dense geometric group and hence is an ideal. Its projection to each simple factor is nonzero, since a compact $\ell$-adic analytic image of dimension zero would be finite. Here the geometric product calculation for distinct parameters follows directly from the product fundamental group, as in \cref{prop:transport}. Thus the representation is geometrically Lie perfect. The uniform open image theorem of Cadoret and Tamagawa~\cite[Theorem 1.1]{CT} gives (ii) after taking the union of the finite exceptional sets.

Open subgroups retain the connected Zariski closure, including after any finite extension. Reductivity gives semisimplicity. Apply the same symplectic invariant calculation as in \cref{thm:arithmetic}, now to the specialized algebraic projectors. The projectors and hyperplane classes descend to the residue field. This proves the assertion in every tensor degree at once.
\end{proof}

For example, in dimension three a general rational line gives, with finitely many exceptions among its rational parameters for each fixed $S$, varieties over $\Q$ with derived arithmetic groups $\Sp_{52}\times\Sp_{54}$ for all $\ell\in S$. The quantifier over primes in \cref{thm:arithmetic} is unrestricted. The line and exceptional sets in \cref{thm:hilbert} may depend on $S$.

\begin{corollary}[Integral parameters]\label{cor:congruence}
Fix the product and the finite prime set in \cref{thm:hilbert}.
In a standard affine chart there are an integer $M>0$ and an
integral vector $a$ such that every integral parameter congruent
to $a$ modulo $M$ belongs to the smooth locus and has full joint
arithmetic image. One may also impose any prescribed finite
collection of nonempty open local conditions in the chart at
additional finite places on rational parameters.
\end{corollary}
\begin{proof}
Write $G$ for the finite quotient detecting the image in the proof
above. Choose a rational point with image $G$. For each conjugacy
class of maximal proper subgroups $H$ choose an element of $G$
fixing no coset of $H$. Such an element exists since the average
number of fixed cosets is one and the identity fixes more than one.
By Chebotarev applied to the specialized finite Galois extension,
choose a different prime realizing each chosen conjugacy class.
Avoid any prescribed finite list, all denominators and all bad
primes of a spread of the finite \'etale cover and the chosen point.
At each selected prime every parameter with the same reduction as
the chosen point lies in the open locus and has the same Frobenius
class, by the finite \'etale specialization over the local integer
ring. Include one good prime even if the quotient is trivial.
The Chinese remainder theorem gives the required integral class,
with $M$ the product of the selected primes. No proper subgroup of
$G$ meets all the chosen classes. The finite-quotient test proves
the claim. Weak approximation permits the additional open local
conditions at the avoided places.
\end{proof}

\subsection{Independent parameters and motive transport}

\begin{proposition}\label{prop:transport}
Fix finitely many even degrees and take the product of their full smooth parameter spaces. The geometric group is the product of all their Johnson symplectic groups. Every power and every mixed product of very general fibres satisfies rational Hodge. At the arithmetic generic point, rational Tate holds for every prime and every finite extension.

For a fixed parameter, these conclusions hold for arbitrary mixed products of $X_j$, $Y_j$, $Q_X$, and every smooth projective variety whose motive is a direct summand of a finite sum of tensor powers and Tate twists of $h(X)$.
\end{proposition}
\begin{proof}
The topological fundamental group of a product of bases is the product of their fundamental groups. Thus the joint monodromy is the independent product, including when some degrees repeat. Pairings can join only copies of the same family parameter and Johnson index. The proofs of \cref{prop:hodge-generators,thm:arithmetic} now apply without alteration.

The containment projectors make $h(X_j)$ a summand of $h(X)$. Formula \cref{eq:two-cayley} makes $h(Y_j)\Lef^{d-j}$ a summand of $h(X_j)$. The quotient has averaging projector $(\Delta_X+\Gamma_\tau)/2$. Consequently all the listed motives belong to the generated category. Apply the Chow projectors to the algebraic classes on tensor powers of $X$. The same argument includes arbitrary sums, tensor products, direct summands and Tate shifts, and is defined over the original arithmetic field when the summand is. The same argument therefore transports \cref{thm:hilbert} to the specialized incidences and quotients.
\end{proof}

\section{Standard conjectures and the complete tensor category}\label{sec:tannakian}

\begin{proposition}\label{prop:standard-conjectures}
For every smooth factorization fibre in characteristic zero, in either parity of $d$, algebraic K\"unneth projectors and an algebraic Lefschetz lowering operator exist. The Lefschetz standard conjecture holds on every power and every mixed product of such fibres. Over $\C$, numerical and homological equivalence agree on these products.
\end{proposition}
\begin{proof}
Outside middle degree, weak Lefschetz, hard Lefschetz and duality identify all cohomology with algebraic ambient classes. Choose algebraic bases and invert their rational intersection matrices. Their exterior products give the K\"unneth projectors in every nonmiddle degree, and subtracting their sum from the diagonal gives the middle projector.

For the Lefschetz class $x+y$, the inverse maps on the nonmiddle strings are represented by the corresponding rational matrices of those basis cycles. Set the lowering operator to zero on the new middle primitive part. This is the required algebraic lowering correspondence. On a product, sums of the raising, lowering and degree operators give the diagonal $\mathfrak{sl}_2$ action. Its primitive projectors and inverse Lefschetz maps are again algebraic.

The Lefschetz star operator on algebraic cohomology is consequently algebraic. By Hodge--Riemann positivity, a nonzero algebraic class pairs nontrivially with its appropriately signed star, so it cannot be numerically trivial. The reverse implication from homological to numerical triviality always holds. This proves equality of the equivalences.
\end{proof}

\begin{theorem}\label{thm:tannaka}
For a very general even-degree fibre, the idempotent-complete tensor category generated by $h(X)$ and $\Lef$, modulo homological equivalence, is semisimple and equals the corresponding numerical category. After the usual parity modification of the symmetry, its cohomological fibre functor identifies it with $\Rep_\Q(G)$ for \cref{eq:common-GSp}. Hodge realization is fully faithful. Every Hodge tensor in this category is algebraic and absolute Hodge, and the corresponding category of motivated motives has the same morphisms. Moreover,
\[
 \Pic\langle h(X),\Lef\rangle_{\mathrm{hom}}
 =\Pic\langle h(X),\Lef\rangle_{\mathrm{num}}
 =\mathbf Z[\Lef].
\]
For independent mixed families, $G$ is the common-multiplier product over all their colors.
\end{theorem}
\begin{proof}
\Cref{prop:standard-conjectures} identifies homological and numerical morphisms, and Jannsen's theorem gives semisimplicity \cite{Jannsen}. Alternatively, full Hodge realization below supplies it directly within this generated category. Algebraic K\"unneth projectors give the parity modification which removes the Koszul sign from the ordinary total-cohomology fibre functor.

A Hodge morphism between tensor constructions is a Hodge tensor after applying Poincar\'e duality. Its algebraicity follows from \cref{prop:hodge-generators}, including duals and Tate twists because the polarizations are algebraic. Applying the defining projectors gives fullness on every direct summand; faithfulness is the definition of homological equivalence. Tannakian duality and \cref{cor:hodge-group} therefore give $\Rep_\Q(G)$ \cite{DeligneMilne}.

Algebraic cycles are absolute Hodge. Motivated cycles are Hodge, and every such tensor here is already algebraic, so adjoining motivated morphisms changes nothing. Finally every character of $G$ is a power of the common multiplier: its kernel is the product of simply connected semisimple symplectic groups, and $G/\prod_i\Sp(U_i)\simeq\mathbf G_m$. Its corresponding invertible motive is $\Lef$.
\end{proof}

This category determines all projected tensor cycle classes and their relations. It does not assert that homologically trivial Chow correspondences vanish. In particular the higher motives can have an unresolved Kimura finite-dimensionality problem even though their homological tensor category is completely determined.

\section{The entire abelian part on every power}\label{sec:abelian}

\subsection{The Hodge-theoretic obstruction}

\begin{lemma}\label{lem:adjoint-bound}
If a rational Hodge structure belongs to the tensor category generated by abelian varieties and Tate structures, its Mumford--Tate Lie algebra has Hodge types only $(-1,1)$, $(0,0)$ and $(1,-1)$.
\end{lemma}
\begin{proof}
Replace the finitely many abelian varieties involved by their product $A$. The Lie algebra of $\MT(H^1(A))$ is a Hodge substructure of $\End H^1(A)$, which has precisely the stated possible types. A tensor representation makes the Mumford--Tate Lie algebra of its image a quotient of this Lie algebra, with a possible weight-torus contribution of type $(0,0)$. Tate twists do not change adjoint types.
\end{proof}

Put $G_{\mathrm{hi}}=\prod_{i>e+1}\Sp(U_i)$. For every such factor, the exact extreme type \cref{eq:extreme-types} gives a nonzero adjoint type
\begin{equation}\label{eq:adjoint-extreme}
 (q_i,-q_i)\text{ in }\mathfrak{sp}(U_i)\simeq\Sym^2U_i(1),
 \qquad q_i\ge3.
\end{equation}

\begin{theorem}\label{thm:abelian-category}
At a very general fibre, \cref{eq:ab-intersection} holds. Degree by degree, the largest abelian-type Hodge substructure of $H^*(X^r)$ is
\begin{equation}\label{eq:ab-invariants}
 H^*(X^r)^{G_{\mathrm{hi}}}.
\end{equation}
Every $M_i$ with $i>e+1$, and hence $h(X)$ for $d\ge4$, is not of abelian type, already at the level of Hodge realization.
\end{theorem}
\begin{proof}
If an object of $\mathcal T_X$ is nontrivial on one higher simple symplectic factor, the induced map from its simple Lie algebra to the object's Mumford--Tate Lie algebra is injective. It respects the adjoint Hodge structures, so \cref{eq:adjoint-extreme} contradicts \cref{lem:adjoint-bound} for an abelian-type object. Thus every such object is trivial on $G_{\mathrm{hi}}$.

Conversely, the quotient of the common-similitude group by $G_{\mathrm{hi}}$ is exactly $\GSp(U_{e+1})$, whose standard Hodge representation is $H^1(C)$ and whose multiplier is $\Q(-1)$. Every representation of this quotient belongs to the curve-generated category. Semisimplicity proves both the category equality and the maximal-substructure assertion. The nonabelian conclusions follow by retaining any higher standard factor.
\end{proof}

\subsection{A Chow projector from scalar Gram matrices}

We construct a Chow projector for the substructure in
\cref{eq:ab-invariants} over the field of definition of the fibre.
The construction uses only scalar pairings between matchings.

\begin{lemma}[Pairing summands of an odd self-dual motive]\label{lem:gram-projector}
Let $M$ be a rational Chow motive with a perfect categorically symmetric pairing $M\otimes M\to\Lef^n$. Suppose its realization is a $2g$-dimensional vector space in one odd degree $n$. For every $s\ge0$, there is an explicit Chow projector on $M^{\otimes2s}$ with image
\[
 (\Lef^{ns})^{\oplus a_g(s)},\qquad
 a_g(s)=\dim(V^{\otimes2s})^{\Sp(V)}.
\]
Its realization is exactly the symplectic invariant subspace. The construction works over the original field, and relatively over a connected smooth base when the projector and pairing are relative.
\end{lemma}
\begin{proof}
Every perfect matching $\alpha$ of $2s$ positions gives a coevaluation map in Chow motives
$u_\alpha:\Lef^{ns}\to M^{\otimes2s}$ and a dual contraction $v_\alpha$. Choose a fixed subset of matching tensors whose realizations form a basis of the symplectic invariant space. One may use the $(g+1)$-noncrossing basis of \cite[Theorem 2.13]{RubeyWestbury}, meaning matchings with no $g+1$ mutually crossing edges.

The matrix
\[
 G_{\beta\alpha}=v_\beta u_\alpha\in\End(\Lef^{ns})=\Q
\]
is invertible. Indeed the invariant bilinear pairing on the tensor power restricts nondegenerately to its trivial isotypic part: that part is orthogonal to every nontrivial irreducible summand. In the signed Brauer convention, an overlaid closed loop has value $\dim(M)=-2g$, so the entries can equivalently be evaluated by closing the matching diagrams.

Let $U$ be the column of the selected $u_\alpha$ and $V$ the row of the selected $v_\beta$. Since $VU=G$ holds between Tate motives, it is an exact Chow identity. Therefore
\begin{equation}\label{eq:gram-idempotent}
 \varepsilon_{M,s}=UG^{-1}V,\qquad
 \varepsilon_{M,s}^2=\varepsilon_{M,s},\qquad
 G^{-1}VU=\id
\end{equation}
splits the asserted Tate summand. Over a connected base $B$, the same scalar identity lies in $\End(\Lef_B^{ns})=\CH^0(B)_\Q=\Q$, so the relative argument is identical. No Pfaffian relation in Chow, and no finite-dimensionality of $M$, is used.
\end{proof}

\begin{theorem}[Universal abelian Chow summands]\label{thm:abelian-projector}
For every even $d$ and every $r$, there is a specified relative Chow idempotent on the $r$th power of the full smooth family whose image on every fibre is of abelian type. At very general complex fibres its realization is \cref{eq:ab-invariants}. It is defined over $\Q$, hence over the generic arithmetic field and after all its extensions.

Write
\[
 P_{\mathrm{low}}=\bigoplus_{i=0}^{e+1}P_i
 \simeq\bigoplus_{a=0}^{n}(\Lef^a)^{\oplus b_a}\oplus h^1(C)\Lef^{e-1}.
\]
The image $A_r$ has the following decomposition in Chow motives on each fibre
\begin{equation}\label{eq:ab-motive-formula}
 A_r\simeq
 \bigoplus_{k+\sum_{i>e+1}2s_i=r}
 \left(P_{\mathrm{low}}^{\otimes k}\Lef^{n\sum_i s_i}\right)^{{\displaystyle\oplus
 \binom{r}{k,(2s_i)_i}\prod_{i>e+1}a_{g_i}(s_i)}}.
\end{equation}
\end{theorem}
\begin{proof}
The self-transpose Johnson projector gives a perfect pairing on $M_i=P_i$. Expand
$(P_{\mathrm{low}}\oplus\bigoplus_{i>e+1}M_i)^{\otimes r}$ into its ordered color summands. On each summand leave all low factors unchanged. If a higher color occurs oddly, choose zero on that summand. If it occurs $2s_i$ times, apply \cref{lem:gram-projector} on those positions. Sum the resulting mutually orthogonal idempotents. All operations are relative Johnson correspondences, graph permutations, pairings and rational scalar matrices, so they give a relative Chow idempotent over the full smooth base.

On any fibre its image is \cref{eq:ab-motive-formula}; \cref{thm:ladder} makes that image a sum of tensor powers of a curve motive and Tate motives. At a very general fibre, symplectic invariant theory identifies its realization with \cref{eq:ab-invariants}, and \cref{thm:abelian-category} proves maximality.
\end{proof}

The choice of pairing basis is part of the construction. A different choice can differ by homologically trivial Chow correspondences, since higher Pfaffian relations have not been imposed in Chow. Maximality of the Hodge realization can also fail at special fibres that acquire additional Hodge tensors. Neither issue affects the exact universal idempotent just constructed.

\subsection{All algebraic intermediate Jacobians}

For a smooth projective complex variety $Z$, let $J_a^p(Z)$ be the abelian subvariety of its ordinary intermediate Jacobian generated by Abel--Jacobi images of algebraically trivial codimension-$p$ cycles. We work up to isogeny.

\begin{proposition}\label{prop:all-jacobians}
For every very general $X$, $J_a^p(X^r)\sim J(C)^{M_{r,p}}$. Moreover,
\[
 N^{p-1}H^{2p-1}(X^r,\Q)
 =N_H^{p-1}H^{2p-1}(X^r,\Q)
 \simeq H^1(C)(1-p)^{\oplus M_{r,p}}.
\]
\end{proposition}
\begin{proof}
A polarizable odd-weight Hodge structure of level at most one becomes $H^1$ of an abelian variety after a Tate twist. By \cref{thm:abelian-category}, it lies in the category of $H^1(C)$. For a symplectic standard Hodge structure with circle weights $1,-1$, the irreducible representation of highest partition $\lambda$ has Hodge level $|\lambda|$. Thus the standard representation is the only nonzero level-one irreducible.

All inclusion maps of the resulting copies of $H^1(C)(1-p)$ into $H^{2p-1}(X^r)$ are algebraic. Indeed $h^1(C)\Lef^{e-1}$ is a direct summand of $h(X)$, and \cref{prop:hodge-generators} applies to the required projected tensors. The correspondences from $C$ have codimension $p$ on $C\times X^r$, so their images have support of codimension at least $p-1$. They also induce all the indicated maps from $J(C)$ into $J_a^p(X^r)$. Conversely an algebraic intermediate Jacobian contributes a level-one Hodge substructure, so no further factor can occur.
\end{proof}

Here is a finite-rank formula for every multiplicity. Let
\begin{equation}\label{eq:ag}
 a_g(s)=\sum_{\substack{\nu\vdash s\\\ell(\nu)\le g}}
 f^{(\nu_1,\nu_1,\ldots,\nu_{\ell(\nu)},\nu_{\ell(\nu)})},
 \qquad a_g(0)=1,
\end{equation}
where $f^\lambda$ is the number of standard tableaux of shape $\lambda$. This is the symplectic invariant dimension from the usual Schur--Weyl decomposition; equivalently it is the number of $(g+1)$-noncrossing matchings. For $s\le g$, it equals $(2s-1)!!$.

Number the Johnson colors $0,\ldots,e-1$, beginning with the curve color, and write $g_0=g(C)$. The multiplicity of the bottom standard representation in $(\bigoplus_iW_i)^{\otimes k}$ is zero for even $k$, and for odd $k$ it is
\begin{equation}\label{eq:muk}
 \mu_k=\sum_{\substack{k_0+\cdots+k_{e-1}=k\\k_0\text{ odd},\ k_j\text{ even }(j>0)}}
 \frac{k!}{\prod_j k_j!}\,
 a_{g_0}\!\left(\frac{k_0+1}{2}\right)
 \prod_{j>0}a_{g_j}\!\left(\frac{k_j}{2}\right).
\end{equation}
This is simply $\Hom(W_0,W_0^{\otimes k_0})$ on the first factor and the invariant space on every other factor. Set
\[
 A_e(t)=\sum_{a=0}^{2e-1}\min(a+1,2e-a)t^a.
\]
The K\"unneth decomposition then gives
\begin{equation}\label{eq:jacobian-multiplicity}
 \sum_pM_{r,p}t^{p-1}
 =\sum_{\substack{1\le k\le r\\k\text{ odd}}}
 \binom rk\mu_k\,t^{(k(2e-1)-1)/2}A_e(t)^{r-k}.
\end{equation}
The exponent records the total middle degree $kn$; the remaining factors contribute ambient even degrees.

In the stable range $a+1\le\min_i g_i$,
\[
 \mu_{2a+1}=e^a(2a+1)!!.
\]
One input is paired with the marked bottom-standard output, and every other edge has an independent color. In particular $\mu_1=1$. If $e\ge2$, $g(C)\ge26$, and
$\mu_3=a_{g_0}(2)+3(e-1)=3e$; the other factors need only $a_g(1)=1$. At the elliptic endpoint $\mu_3=2$.

For $d=4$, $A_2(t)=1+2t+2t^2+t^3$. On $X^2$ the nonzero multiplicities are $(2,4,4,2)$ in codimensions $2,3,4,5$. On $X^3$ they are
\[
 (3,12,24,36,24,12,3)\quad\text{in codimensions }2,3,4,5,6,7,8.
\]
Thus $J_a^5(X^3)\sim J(C_{26})^{36}$.

\subsection{The free quotient and independent curves}

\begin{corollary}\label{cor:quotient-jacobians}
The quotient $Q_X$ retains exactly the even Johnson colors. Its ambient Tate multiplicities are
\begin{equation}\label{eq:quotient-tate}
 b_a^+=1+\left\lfloor\frac{\min(a,n-a)}2\right\rfloor.
\end{equation}
If $4\mid d$, its Hodge tensor category intersects abelian type only in Tate structures, and $J_a^p(Q_X^r)=0$ for every $p,r$ at a very general parameter. The universal abelian Chow summand of every quotient power is then a sum of Tate motives.

If $d\equiv2\pmod4$, the curve color survives. Equations \cref{eq:muk,eq:jacobian-multiplicity}, with only even Johnson indices and $A_e$ replaced by $\sum_a b_a^+t^a$, compute every algebraic intermediate Jacobian.
\end{corollary}
\begin{proof}
The averaging projector retains $P_i$ precisely when $i$ is even. A Tate class in degree $2a$ occurs at indices $0\le i\le\min(a,n-a)$, so counting even indices gives \cref{eq:quotient-tate}. The curve index $e+1$ is odd exactly when $4\mid d$. Apply \cref{thm:abelian-category,thm:abelian-projector,prop:all-jacobians} to the surviving factors. The universal projector commutes with the factor exchanges because those act by scalars on every Johnson summand; it therefore descends through the finite quotient.
\end{proof}

For independent parameters, the abelian-type Hodge category is generated by their bottom curves. The same argument shows that every algebraic intermediate Jacobian of any mixed product is isogenous to a product of powers of these Jacobians. Independence of the symplectic factors prevents additional identifications between the curve colors.

\section{Coniveau, minimal sources and the uniform range}\label{sec:coniveau}

For a smooth projective complex variety $Z$, $N^cH^k(Z)$ is the sum of classes supported on closed subsets of codimension at least $c$. Its Hodge counterpart $N_H^cH^k(Z)$ is the largest rational Hodge substructure having only types $(a,b)$ with $a,b\ge c$. We use the cohomological refined niveau convention
\begin{equation}\label{eq:niveau-definition}
 \Niveau^cH^k(Z)=\sum_{T,\Gamma}\Gamma_*H^{k-2c}(T),
 \quad\dim T=k-2c,\quad
 \Gamma\in\CH^{k-c}(T\times Z)_\Q,
\end{equation}
where $T$ is smooth projective. Thus $\Niveau^c\subset N^c\subset N_H^c$.

\subsection{Exact coniveau on an individual incidence}

\begin{proposition}\label{prop:single-coniveau}
At a very general even-degree fibre,
\begin{equation}\label{eq:single-coniveau}
 \Niveau^cH^n(X)=N^cH^n(X)=N_H^cH^n(X)
 =\bigoplus_{e+1\le i\le d-c}W_i.
\end{equation}
Every $W_i$ has a smooth source of dimension $q_i=2i-d-1$, and no source of smaller dimension can supply it through a Tate-twisted correspondence. The generalized Hodge conjecture and the corresponding niveau equality hold for each $X_j$, $Y_j$ and $Q_X$ in every degree and coniveau.
\end{proposition}
\begin{proof}
Each $W_i$ is simple, and \cref{eq:extreme-types} gives exact Hodge coniveau $d-i$. Its realization through $R_i\subset h(Y_i)$ supplies this coniveau from a smooth source of dimension $q_i=n-2(d-i)$. This gives both geometric coniveau and refined niveau. A smooth variety of dimension less than $q_i$ has no Hodge structure of level $q_i$ in any cohomological degree, so the source dimension is minimal.

The same argument applies to the retained subsets of Johnson summands on $X_j$ and $Q_X$. Formula \cref{eq:effective-ladder} decomposes every $Y_j$ into shifted effective summands of these same simple Hodge structures and Tate pieces. All nonmiddle cohomology is Tate, so it causes no further support condition.
\end{proof}

\subsection{Exact levels of arbitrary representations}

Order the positive Hodge-circle weights of $W_i$ as
\begin{equation}\label{eq:positive-weights}
 \mu_{i,1}\ge\cdots\ge\mu_{i,g_i}>0.
\end{equation}
They are odd integers and $\mu_{i,1}=q_i$. A type $(a,n-a)$ contributes the weight $2a-n$ with its Hodge multiplicity when $a>n/2$. Let $p_i=h^{q_i,0}(R_i)$; precisely the first $p_i$ positive weights equal $q_i$.

\begin{lemma}\label{lem:highest-level}
For an irreducible symplectic representation of highest partition $\lambda_i$, its exact Hodge level is
\begin{equation}\label{eq:highest-level}
 \ell_i(\lambda_i)=\sum_j\lambda_{i,j}\mu_{i,j}.
\end{equation}
An irreducible product constituent in $\bigotimes_iW_i^{\otimes r_i}\otimes\Q(-t)$ has exact Hodge coniveau
\begin{equation}\label{eq:tensor-coniveau}
 t+\frac12\sum_i\left(nr_i-\sum_j\lambda_{i,j}\mu_{i,j}\right).
\end{equation}
The formula describes its entire isotypic part, including every rational subspace of its multiplicity space.
\end{lemma}
\begin{proof}
The circle cocharacter is dominant for the ordering \cref{eq:positive-weights}. A highest-weight vector realizes the maximal value \cref{eq:highest-level}; all other weights subtract nonnegative combinations of positive roots. The longest symplectic Weyl element gives the opposite extreme. Levels add across the independent group factors, proving \cref{eq:tensor-coniveau}.

All rational irreducibles of these split symplectic groups are absolutely irreducible. The Hodge circle lies in the group, so it acts trivially on the equivariant Hom multiplicity space. In a fixed cohomological weight that space has a single Tate type after normalization. It cannot hide any constituent of smaller level.
\end{proof}

\begin{lemma}[Optimal sources before the first lower circle weight]\label{lem:optimal-sources}
Suppose the highest partitions satisfy $\ell(\lambda_i)\le p_i$ for every noncurve factor. Then every corresponding product constituent has an algebraic realization from a smooth source whose dimension is its Hodge level. The curve factor imposes no restriction on its highest partition.
\end{lemma}
\begin{proof}
If $\ell(\lambda_i)\le p_i$, every occupied circle weight is $q_i$, so $\ell_i(\lambda_i)=q_i|\lambda_i|$. The irreducible occurs in $R_i^{\otimes|\lambda_i|}$, realized in the middle cohomology of $Y_i^{|\lambda_i|}$, whose dimension is exactly that level. For the bottom factor all positive weights are one, and every irreducible of highest partition $\lambda_0$ similarly occurs in $H^1(C)^{\otimes|\lambda_0|}\subset H^{|\lambda_0|}(C^{|\lambda_0|})$.

Take the product of these sources. Its relevant cohomological degree and its dimension are the sum of the levels. Algebraic Hodge fullness from \cref{prop:transport} supplies every needed inclusion into the target tensor power: each source motive, with its actual Tate shift, is a summand of powers of $h(X)$. If the target constituent has weight $k$ and source level $a$, the inclusion has shift $(k-a)/2$, so a correspondence of codimension $(k+a)/2$ realizes it. Its support in the target has codimension at least $(k-a)/2$. This also supplies refined niveau because the source dimension is $a$.
\end{proof}

\subsection{The bound \texorpdfstring{$2d-5$}{2d-5}}

\begin{lemma}\label{lem:geometric-genus-bound}
For a noncurve, nontop index, put $s=d-i\ge1$ and $q=q_i\ge3$, so $n=q+2s$. Then
\begin{equation}\label{eq:pg-bound}
 p_i=h^0(Y_i,K_{Y_i})\ge\binom{q+s}{s},
 \qquad q p_i\ge2n-3.
\end{equation}
For the top index, $p_d=1$ and $\mu_{d,2}=n-2$.
\end{lemma}
\begin{proof}
The line bundle $H=\mathcal O_{Y_i}(2,1)$ is very ample and $K_{Y_i}=H^{\otimes s}$. A finite linear projection of the embedding defined by $H$ to $\Pp^q$ gives an injection
$H^0(\Pp^q,\mathcal O(s))\hookrightarrow H^0(Y_i,H^{\otimes s})$. This proves the first inequality. The binomial coefficient is at least $1+qs$: count the constant monomial and the $qs$ monomials using one chosen nonconstant variable. Hence
\[
 q p_i\ge q+sq^2\ge2q+4s-3=2n-3
\]
for $q\ge3$ and $s\ge1$.

The top factor contains the unique holomorphic $n$-form of $X$, so $p_d=1$. Its $H^{n-1,1}$ is nonzero. Otherwise Griffiths transversality would make the top Hodge line a flat complex line, contradicting absolute irreducibility of $\mathbb W_d$. The next largest positive circle weight is therefore $n-2$.
\end{proof}

\begin{theorem}\label{thm:uniform-coniveau}
For every even $d\ge4$, \cref{eq:ghc-range} holds on all powers of a very general fibre. It holds on every mixed product of its associated incidences and quotients. For independent families the bound is the minimum $2d_a-5$ over the nonelliptic factors; any number of elliptic factors may be included.
\end{theorem}
\begin{proof}
Put $n=d-1$ and consider an irreducible constituent of level less than $2n-2$. If a noncurve, nontop partition has length greater than $p_i$, then \cref{lem:highest-level,lem:geometric-genus-bound} give
\[
 \ell_i(\lambda_i)\ge q_i p_i+\mu_{i,p_i+1}\ge2n-2,
\]
a contradiction. If the top partition has a second row, its level is at least $\mu_{d,1}+\mu_{d,2}=2n-2$. Thus every constituent in the asserted range satisfies the hypothesis of \cref{lem:optimal-sources}. That lemma provides an optimal source for every isotypic copy.

More explicitly, let a constituent of $H^k$ have level $a\le k-2c$ and put $c_0=(k-a)/2\ge c$. Its source $T$ has dimension $a$. If $c_0=c$, it already occurs in \cref{eq:niveau-definition}. If $c_0>c$, set $\delta=c_0-c$ and replace $T$ by $T\times\Pp^{2\delta}$. Taking the middle hyperplane class on the projective factor gives the same Hodge structure shifted by $\delta$ inside degree $a+2\delta=k-2c$, on a source of exactly that dimension. The adjusted correspondence has codimension $k-c$. Thus every constituent of $N_H^c$ belongs to $\Niveau^c$. The reverse inclusions always hold.

For independent families, exact levels add, so a total level below the smallest threshold is below every individual threshold. Elliptic factors have only the curve representation and no threshold. The motivic embeddings for the incidences and quotients algebraize all maps to those targets in the same way. This proves the stated transport, including their Tate shifts.
\end{proof}

For the fivefold example in \cref{fig:coniveau}, $Y_5$ is the complete intersection of eight $(1,1)$ divisors in $\Pp^5\times\Pp^6$, with canonical bundle $\mathcal O(2,1)$. Its Koszul resolution gives
$p_5=\binom72\cdot7-8\cdot6=99$; the other terms have no sections or relevant higher cohomology.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.78cm,y=1cm,font=\small]
 \node[anchor=west] at (0,3.3) {$d=6$, $n=5$: positive circle weights and optimal sources};
 \node[anchor=east,text=curveblue] at (2,2.3) {$W_4$};
 \node[anchor=east,text=supportgreen] at (2,1.25) {$W_5$};
 \node[anchor=east,text=highred] at (2,.20) {$W_6$};
 \foreach \j in {0,...,4}{
  \draw[fill=curveblue!7,draw=curveblue!40] (2.5+\j,1.98) rectangle (3.3+\j,2.62);
  \node at (2.9+\j,2.3) {$1$};
  \draw[fill=supportgreen!7,draw=supportgreen!40] (2.5+\j,.93) rectangle (3.3+\j,1.57);
  \node at (2.9+\j,1.25) {$3$};
 }
 \foreach \j/\w in {0/5,1/3,2/3,3/3,4/3}{
  \draw[fill=highred!7,draw=highred!40] (2.5+\j,-.12) rectangle (3.3+\j,.52);
  \node at (2.9+\j,.20) {$\w$};
 }
 \node at (7.9,2.3) {$\cdots$};\node at (7.9,1.25) {$\cdots$};\node at (7.9,.20) {$\cdots$};
 \node[anchor=west,text width=4.3cm,align=left] at (8.5,2.3) {curve powers supply all partitions};
 \node[anchor=west,text width=4.3cm,align=left] at (8.5,1.25) {$p_5=99$; two top weights give level $6$};
 \node[anchor=west,text width=4.3cm,align=left] at (8.5,.20) {one top weight; the second gives level $8$};
 \draw[supportgreen,very thick,rounded corners] (2.39,.82) rectangle (4.41,1.68);
 \draw[highred,very thick,rounded corners] (2.39,-.23) rectangle (4.41,.63);
 \node[align=left,text width=11.5cm,anchor=west] at (1,-1.2)
 {All constituents of level at most $7$ have sources of exactly their level. The primitive exterior square of $W_6$ first requires a new support, at level $5+3=8$.};
\end{tikzpicture}
\caption{The geometric genus bound keeps the relevant weights of each lower effective model at their maximal value. The top Calabi--Yau factor has a single top weight, so its primitive exterior square determines the first threshold not supplied by this construction.}
\label{fig:coniveau}
\end{figure}

\subsection{A finite list for the remaining all-power support problem}

The same representation calculation states the remaining problem exactly. Let
\begin{equation}\label{eq:fundamental-exterior}
 F_{i,a}=\ker\!\left(\bigwedge^aW_i\longrightarrow\bigwedge^{a-2}W_i(-n)\right),
 \quad
 c_{i,a}=\frac{an-\sum_{j=1}^{a}\mu_{i,j}}2,
 \quad1\le a\le g_i.
\end{equation}
These are the ordinary primitive exterior powers of symplectic vector spaces.

\begin{theorem}\label{thm:finite-ghc}
Generalized Hodge on every power of $X$, in every degree and coniveau, is equivalent to the finite list
\begin{equation}\label{eq:finite-support}
 F_{i,a}\subset N^{c_{i,a}}H^{an}(X^a,\Q)
 \qquad(e+1\le i\le d,\ 1\le a\le g_i).
\end{equation}
All conditions for the curve factor, and all conditions with $a\le p_i$, already hold. The theorem is valid more generally for a smooth projective variety with algebraic Tate cohomology and odd-weight symplectic summands of possibly different weights, provided their projectors and perfect pairings are algebraic and their joint Hodge group is the independent full product.
\end{theorem}
\begin{proof}
The summand $F_{i,a}$ has highest weight $\omega_a$ and exact level $\sum_{j\le a}\mu_{i,j}$. It is algebraically projected. Since the middle degree is odd, ordinary exterior projection is represented by the geometric symmetrizer $a!^{-1}\sum_{\sigma\in S_a}\Gamma_\sigma$ after applying $p_i^{\otimes a}$. Let $L$ insert the inverse symplectic form and $\Lambda$ contract, normalized by $\Lambda L(1)=g_i$. On $L^jF_{i,a-2j}$, $L\Lambda$ has eigenvalue $j(g_i-a+j+1)$. Thus
\[
 \prod_{j=1}^{\lfloor a/2\rfloor}
 \left(1-\frac{L\Lambda}{j(g_i-a+j+1)}\right)
\]
is an algebraic cohomological projector onto $F_{i,a}$. This proves necessity.

For sufficiency, write a highest partition as $\lambda=\sum_a m_a\omega_a$, where $m_a=\lambda_a-\lambda_{a+1}$. The Cartan component in $\bigotimes_aF_{i,a}^{\otimes m_a}$ is the irreducible of highest weight $\lambda$. Products of the hypothesized supports give coniveau
\[
 \sum_a m_ac_{i,a}
 =\frac{n|\lambda|-\sum_j\lambda_j\mu_{i,j}}2.
\]
The symplectic first fundamental theorem makes the Cartan projection and every equivariant map between its tensor occurrences algebraic, using contraction, inverse-pairing insertion and permutations. Such degree-preserving algebraic correspondences preserve coniveau; the general shifted statement is proved in \cite[Theorem 1.1 and Corollary 1.2]{ArapuraKang}. Inserting $s$ extra pairings to reach tensor degree $|\lambda|+2s$ adds coniveau $ns$. All multiplicity copies are reached by the same equivariant algebraic Hom spaces. Take products across colors and add the ambient Tate classes. Formula \cref{eq:tensor-coniveau} is then attained on every isotypic part, proving sufficiency.

For $a\le p_i$, the source $Y_i^a$ supplies the required coniveau $a(d-i)$. On the curve factor every positive weight is one, so this covers all $a$. With distinct odd weights $n_i$, the argument replaces $n$ by $n_i$ separately in each color; pairings add coniveau $n_i$. This proves the asserted generality.
\end{proof}

The first top-factor condition beyond \cref{thm:uniform-coniveau} is
\begin{equation}\label{eq:first-ghc-obstruction}
 \ker\!\left(\bigwedge^2W_d\longrightarrow\Q(-n)\right)
 \subset N^1H^{2n}(X^2,\Q).
\end{equation}
Its exact Hodge level is $2n-2=2d-4$. For $d=4$ it has rank $\binom{54}{2}-1=1430$. More fully, the top positive weights are $(3,1,\ldots,1)$ with $27$ entries, so the remaining finite list in that dimension is
\[
 F_{4,a}\subset N^{a-1}H^{3a}(X^a),\qquad2\le a\le27.
\]
The construction above does not give these supports, and the exterior-square condition alone is not asserted to imply the other twenty-five conditions.

\section{Exact Chow statements on every smooth fibre}\label{sec:chow}

The finite correspondence algebra also controls universally defined Chow classes. This section permits either parity of $d$. Let $A(X)=\Q[x,y]\subset\CH^*(X)_\Q$.

\subsection{The full ambient divisor algebra}

\begin{theorem}\label{thm:divisor-ring}
On every smooth factorization fibre, cycle class is injective on $A(X)$, whose degree-$a$ dimension is $\min(a+1,d-a)$. The Chern classes of $T_X$ belong to this ring. For $d\ge4$ it is the entire rational divisor-generated ring.

Put $L=x+y$, $D=x-y$, and let $f_i(L,D)$ be the monic degree-$i$ Johnson eigenpolynomial with leading term $D^i$. Then the complete relation ideal is
\begin{equation}\label{eq:divisor-presentation}
 A(X)\simeq
 \begin{cases}
 \Q[L,D]/(f_e,L^2f_{e-1}),&d=2e,\\
 \Q[L,D]/(f_{e+1},Lf_e),&d=2e+1.
 \end{cases}
\end{equation}
The eigenpolynomials are defined explicitly by
\begin{equation}\label{eq:eigenpolynomial}
 f_i=\sum_{j=0}^{\lfloor i/2\rfloor}c_{i,j}L^{2j}D^{i-2j},\quad c_{i,0}=1,\quad
 c_{i,j}=\frac{(i-2j+2)(i-2j+1)}{2j(2d+1-2i+2j)}c_{i,j-1}.
\end{equation}
\end{theorem}
\begin{proof}
The root-exchange correspondence has the parametrization
\[
 (F,G)=(U\ell,Wm),\qquad(F',G')=(Um,W\ell),
\]
with $\deg U=\deg W=d-1$ and $\deg\ell=\deg m=1$. For the multiplication map $\Pp^{d-1}\times\Pp^1\to\Pp^d$, with hyperplane classes $u,l$ upstairs, intersecting with powers of $u+l$ gives
\[
 \mu_*(u^a)=(d-a)x^a,\qquad \mu_*(u^al)=x^{a+1}.
\]
The exchange parametrization consequently gives the exact Chow formula
\begin{align}\label{eq:exchange-divisors}
 J_*(x^ay^b)={}&(d^2-d(a+b)+2ab)x^ay^b\notag\\
 &+b(d-b+1)x^{a+1}y^{b-1}
 +a(d-a+1)x^{a-1}y^{b+1}.
\end{align}
The finite-support argument of \cref{sec:johnson} includes repeated-root points.

On formal homogeneous polynomials, this is the differential operator
\begin{equation}\label{eq:johnson-differential}
 J=d^2+(D^2-L^2)\partial_D^2-2dD\partial_D.
\end{equation}
In degree $a$ it is triangular on $L^{a-i}D^i$, with distinct eigenvalues $\theta_i$ for $0\le i\le a$. Thus $p_iA^a(X)=0$ when $i>a$. On the other hand, \cref{eq:chow-range} gives $\CH^a(P_i)=0$ for $a\ge i$ on every higher index. Every ambient class therefore lies in the lower Tate part. Its cycle class is injective there. The Hilbert function follows from weak and hard Lefschetz. The tangent-normal sequence gives
\[
 c(T_X)=\frac{(1+x)^{d+1}(1+y)^{d+1}}{(1+x+y)^{d+1}},
\]
and Lefschetz identifies the whole rational Picard group with the two ambient divisors when $\dim X\ge3$.

Comparing coefficients in \cref{eq:johnson-differential} gives \cref{eq:eigenpolynomial} and
\[
 Df_i=f_{i+1}-\frac{i(2d+2-i)}{(2d+3-2i)(2d+1-2i)}L^2f_{i-1}.
\]
Consecutive $f_i$ are coprime: at $L=0$ they are powers of the nonzero projective coordinate $D$, and at $L\ne0$ a common root propagates down the recurrence to $f_0=1$. The displayed relations in \cref{eq:divisor-presentation} vanish by the forbidden Johnson index and the length of the last Tate string. Their Hilbert series are respectively
\[
 \frac{(1-t^e)(1-t^{e+1})}{(1-t)^2},\qquad
 \frac{(1-t^{e+1})^2}{(1-t)^2}.
\]
They agree with the established Hilbert function, proving equality of the complete ideals.
\end{proof}

Equivalently, this algebra is the Macaulay apolar algebra of its volume polynomial
\[
 \int_X(sx+ty)^{d-1}
 =\sum_{a=0}^{d-1}\binom{d-1}{a}\binom{d+1}{a+1}s^at^{d-1-a}.
\]
The binomial coefficients identify the homogeneous Narayana polynomial with this normalization. All these are identities in the Chow subring.

\subsection{Universally defined correspondences}

For the full smooth family $\mathcal X\to B_d$, denote the image of restriction from its relative $r$th power by $\GDCH^*(X^r)$. This notation refers to the whole Grassmannian family.

\begin{theorem}\label{thm:franchetta}
For every smooth fibre, cycle class is injective on $\GDCH^*(X)$ in every codimension, and on $\GDCH^a(X^2)$ for $a\le n$. In middle correspondence degree, composition gives the exact algebra
\begin{equation}\label{eq:universal-algebra}
 \GDCH^n(X^2)\simeq
 \prod_{a=0}^{d-1}\operatorname{Mat}_{\min(a+1,d-a)}(\Q)
 \times\Q^{\lceil d/2\rceil}.
\end{equation}
In particular a universally defined homologically trivial degree-preserving correspondence is zero in Chow.
\end{theorem}
\begin{proof}
The whole single incidence is a Grassmann bundle over $P=\Pp(S_d)^2$. Its Grassmann tautological Chern classes restrict on a fixed fibre to polynomials in $x+y$, because the chosen coefficient plane $V$ is constant there. The Grassmann-bundle formula and localization from the full parameter space to $B_d$ give $\GDCH^*(X)=A(X)$.

On $P\times P$, the two product lines span a two-dimensional space except on
\[
 D=P\times_{\Pp(S_{2d})}P.
\]
This exceptional locus is finite over $\Pp(S_{2d})$ and has dimension $2d$. The universal square over the rank-two open is a $\Gr(d-2,2d-1)$ bundle, whereas over $D$ it is a $\Gr(d-1,2d)$ bundle. Their fibre-dimension difference is $d+1$, so the latter locus has codimension $2d-(d+1)=n$ in the universal square.

Below codimension $n$, localization therefore leaves only ambient external products. At codimension $n$, the exceptional locus adds only the fundamental classes of its orbital components, indexed by intersection sizes of middle subsets. These restrict to the exact Johnson orbitals. The total equal-product incidence is finite flat over the tautological parameter plane. The squarefree locus is nonempty on every smooth fibre, and any possible additional top-dimensional contribution over its complement would have dimension less than $n$. Thus no boundary class is missing. The tautological Chern classes on the rank-two stratum again restrict to ambient polynomials, using the two product lines and the constant coefficient space. We obtain
\[
 \GDCH^a(X^2)\subset A^a(X^2)\quad(a<n),\qquad
 \GDCH^n(X^2)\subset A^n(X^2)+\sum_{i=0}^d\Q p_i.
\]

The lower Tate projectors are themselves ambient: the ambient bases and their intersection-dual bases supply every matrix unit in their Tate degrees. Each higher $p_i$ has nonzero realization. For $q_i>0$ this follows from its nonzero extreme type; when $q_i=0$, its effective model is the nonzero augmentation of a finite complete intersection of degree greater than one. Ambient correspondences annihilate all these higher realizations. Thus a homologically trivial expression has zero coefficient at each higher $p_i$, and its remaining ambient part is zero by \cref{thm:divisor-ring} and K\"unneth. This proves injectivity and the exact algebra \cref{eq:universal-algebra}.
\end{proof}

This theorem concerns the stated codimensions of the relative square. It gives no injectivity assertion for an arbitrary cycle on a special fibre, for every codimension of the square, or for the relative cube.

\begin{corollary}[Universal correspondences and Chow vanishing]\label{cor:universal-bloch}
Let $d$ be even and let $\gamma\in\GDCH^n(X^2)$ be induced by a correspondence on the full smooth family. Suppose at a very general parameter its contravariant cohomological action satisfies
\[
 \gamma^*H^*(X,\Q)\subset N_H^cH^*(X,\Q).
\]
Then its covariant action on dimensionally indexed Chow groups satisfies
\[
 \gamma_*\CH_j(X_K)_\Q=0\qquad(j<c)
\]
on every smooth fibre where it specializes and after every extension $K$ of its ground field.
\end{corollary}
\begin{proof}
The exact coniveau decomposition of \cref{prop:single-coniveau}, together with the ambient Tate projectors, gives a universally defined cohomological projector $e_c$ onto $N_H^cH^*(X)$. It retains ambient degree-$2a$ projectors for $a\ge c$ and higher $p_i$ for $d-i\ge c$. Put $p_c=e_c^t$. The transpose ambient projector acts on $\CH_j$ only at $j=a$, and the higher projectors annihilate $\CH_j$ for $j<d-i$ by \cref{eq:chow-range}. Thus $p_c$ annihilates every $\CH_j$ with $j<c$.

The contravariant hypothesis says $e_c\gamma^*=\gamma^*$. Transposition gives the covariant cohomological identity $\gamma p_c=\gamma$. The difference is universally defined and homologically trivial. Its cohomology is flat in the family, and \cref{thm:franchetta} makes the identity exact in Chow on every smooth fibre. It remains exact after any field extension, proving the assertion.
\end{proof}

\section{The threefold quotient and its double-quintic partner}\label{sec:reye}

Take $d=4$. A functional $\lambda\in V^\perp\subset S_8^*$ gives the symmetric form
\[
 B_\lambda(F,G)=\lambda(FG)\quad\text{on }S_4.
\]
In the monomial basis this is the $5\times5$ Hankel matrix $(\lambda_{a+b})_{0\le a,b\le4}$. The five-dimensional space $V^\perp$ therefore defines a projective four-plane in the space of symmetric forms. The factor-exchange quotient $Q_X$ is its orthogonal linear section of $\Sym^2\Pp^4$, disjoint from the diagonal by smoothness. It is a Reye congruence threefold.

Hosono--Takagi's regularity criterion identifies smoothness of this section with regularity of the four-plane; their orthogonal double-quintic symmetroid $T$ is then smooth as well \cite[\S2.4, Proposition 2.4.1]{HosonoTakagi}. Their Theorem 8.0.2 gives a Fourier--Mukai equivalence for these smooth mutually orthogonal sections. Its hypotheses apply to the Hankel subfamily: they require regularity of the actual section, not generality in the larger space of all symmetric matrices.

\begin{corollary}\label{cor:reye}
For a very general smooth Hankel parameter, every power and every mixed product of $Q_X$ and $T$ satisfies rational Hodge. Their only non-Tate simple Hodge structure is the rank-$54$ top Johnson factor, with full $\Sp_{54}$ Hodge group. Every algebraic intermediate Jacobian of every such mixed product vanishes. Generalized Hodge and refined niveau agree with Hodge coniveau in effective weights at most three on these products.
\end{corollary}
\begin{proof}
Both threefolds have $h^{1,1}=1$, $h^{2,1}=26$ and $H^1=H^5=0$ by \cite[Proposition 2.4.1]{HosonoTakagi}. The Mukai vector of the Fourier--Mukai kernel and that of its inverse are algebraic correspondences whose total cohomological actions are inverse by Grothendieck--Riemann--Roch. Algebraic correspondences preserve parity. Since the only odd cohomology on either side is in degree three, the codimension-three components induce mutually inverse algebraic maps on $H^3$. Adding the four Tate degree maps gives a graded homological-motive isomorphism.

The quotient retains $W_4$ and removes the genus-$26$ curve factor $W_3$. The Hodge, Jacobian and coniveau assertions now follow from \cref{prop:transport,cor:quotient-jacobians,thm:uniform-coniveau} and the algebraic degree-preserving identification with $T$. In particular the generalized-Hodge transfer is through maps on cohomology induced by algebraic correspondences, so it preserves the source dimensions used for niveau.
\end{proof}

\section{The first missing support}
For odd $d$ the symmetric middle pairing introduces orientation tensors. Even in the symplectic case, a Chow relation between Pfaffian cycles or multiplicativity of a Chow--K\"unneth decomposition would require information beyond the square correspondence theorem.

\subsection*{Open question}
For even $d\ge4$ and very general $X$, is the primitive exterior square of $W_d$ supported on a divisor of $X^2$, as in \cref{eq:first-ghc-obstruction}? Its Hodge level drops by two because the holomorphic top form occurs once. To obtain geometric coniveau one, a correspondence must realize that drop on the entire primitive summand. Already for threefolds this asks for a support for a rank-$1430$ space.

\end{document}